\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs}
\usepackage[mathscr]{eucal}
\usepackage[a4paper,textwidth=148mm,textheight=231mm,centering,headsep=6mm]{geometry}
\usepackage{xcolor}
\definecolor{inklink}{HTML}{125267}
\usepackage[colorlinks=true,linkcolor=inklink,citecolor=inklink,urlcolor=inklink,
  pdfdisplaydoctitle=true,bookmarksnumbered=true]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={Genus seven and its fields of definition for abelian fourfolds}, pdfauthor={Ziqian Wang}}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{rem}[thm]{Remark}
\numberwithin{equation}{section}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\one}{\mathbf 1}

\newcommand{\Gm}{\mathbb G_m}

\newcommand{\Gal}{\operatorname{Gal}}

\allowdisplaybreaks[1]
\newcommand{\Sp}{\operatorname{Sp}}
\newcommand{\GSp}{\operatorname{GSp}}
\newcommand{\R}{\mathbb R}

\newcommand{\alg}{{\overline{\Q}}}
\newcommand{\End}{\operatorname{End}}

\title[Genus seven and its fields of definition]{Genus seven and its fields of definition\\ for abelian fourfolds}
\author{Ziqian Wang}
\date{December 29, 2026}
\begin{document}
\begin{abstract}
For a dominant rational family of principally polarized abelian
fourfolds we determine, at a set of parameters of height density
one, the least field degree of a curve realizing the geometric
minimum genus. The minimum genus is seven over the algebraic
numbers and eight over the maximal solvable field. The least
degree for genus seven is $765$, and the least Galois degree is
$|\operatorname{Sp}_8(\mathbb F_2)|6^{255}$. If every step in
a tower has degree at most $b$, the minimum total degree changes
at $b=120$ and $b=255$. We describe all geometric realizations
by lattices with three curves above each, and obtain growth of
order $X^{9/8}$ for the number of classes of field degree at most
$X$. We determine the joint cubic action over the full torsion
field enlarged by solvable extensions for prescribed finite
lists. A Frobenius and ray class argument gives simultaneous
independence results at infinitely many levels of a fixed source.
The proof also gives uniform subpolynomial counts for primitive
kernels in families missing a generic abelian factor.
\end{abstract}
\maketitle

\section{Introduction}
For an abelian variety $A$ over $\Q$ let $\gamma_k(A)$
be the least genus of a smooth projective geometrically
connected curve $D/k$ with a surjection $J(D)\to A$
over an algebraic closure. Write $\Q^{\rm sol}$ for the
maximal solvable extension of $\Q$ and put
\[
              e(k)=[k\Q^{\rm sol}:\Q^{\rm sol}]
\]
for any number field $k$. We use the natural logarithm
and geometric isogenies unless specified otherwise.

\begin{thm}\label{sc:main}
There is a family of principally polarized fourfolds
$A/\Q$ on a rational parameter space, dominant over
$\mathcal A_4$, with the following properties on a
fixed set of height density one.
\begin{enumerate}
\item $A$ has full adelic image, geometric endomorphism
ring $\Z$ and Mumford--Tate group $\GSp_8$.
\item One has
\[
         \gamma_{\alg}(A)=7,\qquad
         \gamma_{\Q^{\rm sol}}(A)=\gamma_{\Q}(A)=8 .
\]
\item The minima of $[k:\Q]$ and of $e(k)$ over number
fields with $\gamma_k(A)=7$ are both $765$ and are
attained simultaneously. More precisely there is a
transitive Galois set of $765$ letters such that for
$e(k)<2187$,
\[
     \gamma_k(A)=7
      \quad\Longleftrightarrow\quad
          k\text{ contains the field of a letter}.
\]
For every other $k$ in this range one has $\gamma_k(A)=8$.
\end{enumerate}
All the stated minima are unchanged if the surjection
is required to be defined over the field of the curve,
or if one allows products of Jacobians of the same total
genus. The examples include infinitely many pairwise
geometrically nonisogenous fourfolds.
\end{thm}

Bardelli, Ciliberto and Verra \cite{pfBCV} proved that the
minimum genus is seven for a general complex fourfold and
classified the curves realizing it. The geometric degrees underlying
$765=(2^8-1)\cdot3$ already occur in that work. The question here
is the minimum degree of a field of definition, with no
restriction on the isogeny used to realize the quotient.
Arithmetic realization involves two different cubic covers.
Even connectedness of one does not by itself settle
connectedness after pullback along the other. A second
difficulty is that \emph{all} isogenies must be considered,
with no initial bound on their degree or polarization.

We use Tsimerman's approach to passing from geometric to
arithmetic exclusions \cite{scTsi}. In dimension four we
use the bound of \cite[Theorems~2.3 and~3.1]{pfBCV}
directly, respecting the exceptional genus seven.
In particular we do not invoke a geometric exclusion of
genus $2g-1$ at $g=4$. Our form of the large-orbit
argument uses the index of the symplectic part of the
adelic image, with no dependence on the degree of a
chosen ground field. For a primitive map of multiplier
$a$ to a target of dimension less than $2g$ the lower
bound in the full image case is
\[
     c_{2g}(a)(a a_0)^{g-1/2},\qquad
     c_n(a)=\prod_{\ell\mid a}\frac{1-\ell^{-n}}{1-\ell^{-1}},
      \qquad a_0=\prod_{v_\ell(a)\ {\rm odd}}\ell .
\]
The exponent is optimal for the transported lattices.
We combine it with functional transcendence and counting
in Theorem~\ref{sc:uniform-thm}. This bounds the primitive
multipliers for every constructible target missing a
generic quotient. No conjectural input on periods or
$L$-values is needed.

The first field calculation has two parts. A comparison of
branch divisors on a common uniformizing space forces
transitivity of the perfect residual. A low-index
calculation with two nested subspaces rules out extra
isogenies that could decrease the field degree. The final
descent uses a polarized identification of the Prym to
remove the deck automorphism.

\subsection{Further results and the order of choices}

Here are four consequences for the same rational family.
Each finite choice of auxiliary data is made before selecting
a density-one set of parameters. A fixed finite collection of
such requirements can always be imposed on the same set.

\begin{enumerate}
\item Every geometric realization of genus seven occurs in a
triple over an admissible lattice, with no degree cutoff
(Theorem~\ref{th:allpoints}). The curve descends with a map
to its own field of moduli. Its degree is between one and
three times the lattice degree. This yields the counting law
of Theorem~\ref{sc:asymp}.
\item Over $\Q$, and over the maximal solvable extension, the
first two individual class degrees are $765$ and $34425$.
If each successive field degree is bounded by $b$, the smallest
total degree is infinite below $120$, then $42840$ until $255$,
and $765$ thereafter. Theorem~\ref{th:tower} also holds after
adjoining large classes of auxiliary fields, including all
lower-dimensional torsion as in Lemma~\ref{tw:sections}.
\item Over $E_A=\Q^{\rm sol}\Q(A_{\rm tors})$, each preassigned
finite union of admissible orbits has a product of symmetric
groups of degree three with one parity condition per symplectic
orbit, under the finite prescription in
Theorem~\ref{sc:independent-extensions}. In particular any $254$
of the $255$ first splitting fields are jointly linearly disjoint,
but all $255$ together satisfy one sign relation.
Theorem~\ref{sc:normal} gives the least Galois degree.
\item After selecting a source, there is a positive-density set
of primes on which arbitrarily large new denominators are
allowed at once. Each triple in this range has full symmetric
group over $E_A$. For squarefree new part the degree of choosing
one letter in each of any $s$ distinct triples is $3^s$
there (Theorems~\ref{th:infinite-primes} and~\ref{th:squarefree}).
The prime set can depend on the source. We give no assertion of
simultaneous irreducibility for all unrestricted marks.
\end{enumerate}

The proofs have separate inputs. Sections~\ref{sc:lattice}--\ref{sc:uniform}
give the source-uniform bound for primitive kernels. The first
degree computation in Section~\ref{sc:seven} uses the two
classical Prym correspondences, a transitivity argument and
descent. In the later results the simple branch calculation,
integral monodromy on critical divisors and the horizontal
boundary calculation are used to distinguish entire systems
of cubic fields. Finally we use reduction at finitely many
suitable places of the same fourfold to pass to infinitely many
Hecke levels.

\section{An orbit estimate at the critical exponent}
\label{sc:lattice}

Let $T$ be a self-dual symplectic $\Z_\ell$-lattice of
rank $n=2g$ with pairing $\psi$. Let $L$ be a lattice in
$T\otimes\Q_\ell$ such that
\[
      T\subset L,\qquad \ell^{-1}T\not\subset L .
\]
Write $m\ge0$ for the least integer such that
$\ell^m\psi$ is integral on $L$. Then $L\subset\ell^{-m}T$.
No basis diagonalizing $L$ relative to $T$ is assumed
symplectic.

\begin{prop}\label{sc:local}
Put $k=\lceil m/2\rceil$. For $m>0$ we have
\begin{equation}\label{sc:exactfactor}
 [\Sp(T):\operatorname{Stab}_{\Sp(T)} L]\ \ge\
 \ell^{(n-1)(k-1)}\frac{\ell^n-1}{\ell-1}.
\end{equation}
Equality is attained for $m=1$ and, if $g\ge2$, for every
even $m$. For odd $m>1$ and $g\ge2$ the ratio of the minimum
to the displayed bound is bounded solely in terms of $g$.
For $m=0$ the orbit has size one.
\end{prop}

\begin{proof}
Write $p=\ell$. In an integral Smith basis of $T$, write
$L=\bigoplus_i p^{-b_i}\Z_p e_i$, with $0=b_1\le\cdots\le b_n\le m$
and $B=\sum b_i$. For $G=\Sp(T)$ and $P=\operatorname{Stab}_G L$,
\begin{equation}\label{sc:entries}
 x\in P\ \Longleftrightarrow\
   v_p(x_{ij})\ge (b_j-b_i)_+ \quad (x\in G).
\end{equation}
Indeed inclusion suffices by the determinant. If $m=0$ then $L=T$.
We assume $m>0$, and set $r=\#\{i:b_i=0\}$ and
$c_n=(1-p^{-n})/(1-p^{-1})<2$.
Our goal is $c_n p^{(n-1)k}$.
In dimension two $b_2=m$ by unimodularity, and the orbit of a
primitive line modulo $p^m$ has size $c_2 p^m$. The same line
count in dimension $n$ proves the claim whenever $r=n-1$, since
then $b_n=m$ and the orbit has size $c_n p^{(n-1)m}$.
We may assume $n\ge4$ and $r\le n-2$.

The first row of a Haar-random element of $G$ is a uniform primitive
covector by symplectic completion. The additive measure of the
row lattice in \eqref{sc:entries} is $p^{-B}$, of which a fraction
$1-p^{-r}$ is primitive. Define $u$ by $\psi(z,u)=z_1$, write
$H=u^\perp=\langle e_2,\ldots,e_n\rangle$, and let $Q$ be the
stabilizer of $u$ in $G$. Left multiplication by $Q$ fixes the
first row. Counting the cosets of $P$ in $QP$ gives
\begin{equation}\label{sc:row}
 [G:P]\ge p^B\frac{1-p^{-n}}{1-p^{-r}}\,[Q:Q\cap P].
\end{equation}
The last column is a uniform primitive vector. Its allowable
lattice has additive measure $p^{B-nb_n}$ and the primitive
fraction there is at most $1-p^{-n}$. Thus
\begin{equation}\label{sc:last}
                    [G:P]\ge p^{n b_n-B}.
\end{equation}

Let $s_j$ be the divisibility exponent of $e_j$ in
$H/\Z_pu$ for $j>1$, with value $+\infty$ on zero. At most
one $s_j$ is positive. If $d=b_j-s_j\ge k$, write
$e_j=c u+p^{s_j}v$ with $v$ primitive modulo $u$.
For a uniform $x\in Q$, $xv$ is uniform on this primitive
set in $H$, since the primitive isotropic pair extends to a
symplectic basis. For $x\in Q\cap P$ one must have
\[
 xv-v\in D_j=\bigoplus_{a>1}p^{(d-b_a)_+}\Z_p e_a,\qquad
 C=\sum_{a>1}(d-b_a)_+ .
\]
Indeed these are the conditions on $x e_j-e_j$. The probability
is at most $p^{-C}/(1-p^{-(n-2)})$. When $s_j=0$, take
$v=e_j\in D_j$ and put $z=\dim\operatorname{im}(D_j\to H/(\Z_pu+pH))$.
Then $1\le z\le n-2$ and the exact probability is
\[
                  p^{-C}\frac{1-p^{-z}}{1-p^{-(n-2)}}.
\]
In particular
\begin{equation}\label{sc:columnsum}
 B+C=\sum_{a>1}\max\{b_a,d\}\ge (n-1)k+s_j.
\end{equation}

If $r=1$, \eqref{sc:row} already supplies the entire factor $c_n$.
Whenever some $d\ge k$ the column bound suffices, since
$p(1-p^{-(n-2)})\ge1$. Otherwise $b_n=m$. In fact, if $b_n<m$,
a pair realizing the maximum denominator has indices $i,j>1$,
and the pairing on $H$ factors through $H/\Z_pu$, giving
\[
 m=b_i+b_j-v_p(\psi(e_i,e_j))
       \le (b_i-s_i)+(b_j-s_j)\le 2(k-1)<m .
\]
Thus $s_n>0$ and all $b_j$ with $j<n$ are at most $k-1$.
Here $k\ge2$ since $r=1$. We get
$n b_n-B\ge(n-1)m-(n-2)(k-1)\ge(n-1)k+1$.
Use \eqref{sc:last} and $c_n<2$.

Now $2\le r\le n-2$. Fix a highest column $j$ with $b_j=b_n$.
We can permute the first $r$ basis vectors so that $s_j=0$,
since their dual vectors under $\psi$ are independent modulo $p$.
Thus $d=b_n\ge k$, the latter because $m\le2b_n$.
Let $U\subset\bar H=H/pH$ be the span of the highest columns
modulo $p$. In this case $D_j\bmod p=U$. Combining the row and
column estimates gives the desired bound if $z=1$, since
$r\le n-2$. It remains to supply at most a factor $p$ for $z\ge2$.

We give the extra condition explicitly. Put $J=\langle\bar u,\bar e_j\rangle$.
Then $U\not\subset J$ since $z\ge2$. We may also arrange
$J^\perp\not\subset U$. Indeed $\dim U\le n-2$ and the only
problem would be $U=J^\perp$. In that case $\bar u\in U$ and
$\dim U\ge3$. Replace $e_j$ by a highest basis column outside
$J$, keeping $u$ fixed. The space $U$ and $z$ do not change,
and the new orthogonal space is different.
Choose a vector of $J^\perp$ outside both $U$ and $U^\perp$,
possible since a vector space is not the union of two proper
subspaces, also in characteristic two. Lift it to a vector $w$
orthogonal to $u,e_j$ by primitive symplectic completion.
The $p$ transvections
\[
             x\longmapsto x+a\psi(x,w)w,\qquad 0\le a<p ,
\]
fix both $u,e_j$ and send $U$ to $p$ distinct subspaces on
reduction. On the other hand $P$ preserves $U$ by
\eqref{sc:entries}. Within $Q$ the set satisfying the column
test $xe_j\in D_j$ contains all the corresponding right
translates of $Q\cap P$, pairwise disjoint. This supplies the
factor $p$, proving \eqref{sc:exactfactor}.

For $m=1$ adjoin $p^{-1}$ times a primitive vector. For even
$m=2s>0$, $g\ge2$, take $L_0=T+p^{-s}H$ with $H$ the
perpendicular of a primitive vector. Since $H$ contains a
unimodular pair this has the indicated $m$. Its orbit consists
of primitive hyperplanes modulo $p^s$, realizing equality.
For odd $m=2s+1>1$ adjoin $p^{-s-1}v$ to $L_0$, where
$v\in H$ is primitive modulo its radical. Pairing with a
partner in $H$ gives the stated denominator. For each $L_0$
the extension is specified by a line in $L_0/pL_0$, so its
orbit is at most $c_n$ times the lower bound.
\end{proof}

\section{Large orbits with variable ground field}
\label{sc:orbit-sec}

For a principally polarized $A/k$ of dimension $g$, where
$k\subset\alg$, let
\[
      I(A/k)=
      [\Sp_{2g}(\widehat\Z):
        \rho_A(G_k)\cap\Sp_{2g}(\widehat\Z)] .
\]
When this is finite, $\End_{\alg}A=\Z$ and the Hodge
group is $\Sp_{2g}$. Indeed every endomorphism commutes
with an open symplectic subgroup after a finite field
extension. For the Hodge group use the containment of
connected algebraic monodromy in the Mumford--Tate
group over any number field of definition, by absolute
Hodge cycles \cite{scDel}.

Let $B/\alg$ be principally polarized of dimension $g+h$
with $0\le h<g$, containing $A$ up to isogeny. The
geometric Hom group from $A$ to $B$ is free of rank one.
For a generator $f$ put
\begin{equation}\label{sc:cost}
                         f^*\lambda_B=a\lambda_A .
\end{equation}
This is equality of polarizations and $a$ is a positive
integer independent of the sign. We call $a$ the
primitive multiplier.
\begin{thm}\label{sc:orbit}
With $I=I(A/k)<\infty$, and $a_0,c_n(a)$ as in the introduction,
the orbit of the polarized moduli point of $B$ satisfies
\[
             \#(G_k\cdot[B])\ge I^{-1}c_{2g}(a)(a a_0)^{g-1/2}.
\]
The same bound holds for the orbit of the transported
Tate lattice alone.
\end{thm}
\begin{proof}
Let $Z=f(A)$. At $\ell$ set
\[
          T=T_\ell A,\qquad
          L=(V_\ell f)^{-1}T_\ell Z .
\]
We have $T\subset L$ and $\ell^{-1}T\not\subset L$,
since otherwise $f$ kills $A[\ell]$ and factors through
$[\ell]$. The induced polarization on $Z$ has at least
one elementary divisor equal to one. In fact its kernel
embeds in the complementary $h$-fold as the intersection
of the two factors, by dualizing the quotient by $Z$.
Thus it needs at most $2h$ local generators. In the
coordinates on $L$ the alternating form is $a\psi$,
so the least $m$ in Proposition~\ref{sc:local} is precisely
$v_\ell(a)$.

The lattice is unchanged by a polarized isomorphism of
targets, by uniqueness of the generator up to sign.
Its Galois transforms are obtained by applying $\rho_A$
to the lattice. Hence the orbit of $[B]$ has size at
least that of the adelic lattice. In the full symplectic
group the latter orbit is a product of the local indices,
and restriction to the subgroup costs at most $I$.
Use Proposition~\ref{sc:local} and the identity
$\prod_\ell\ell^{2\lceil v_\ell(a)/2\rceil}=a a_0$.
\end{proof}

\begin{lem}\label{sc:complete}
Over $\C$, let $f:A\to B$ be any map of abelian varieties
satisfying \eqref{sc:cost} for a positive integer $a$, with
the indicated principal polarizations and dimension
difference $h\ge0$. There exist a principally polarized $h$-fold $C$ and
a polarized isogeny $A\times C\to B$ extending $f$,
with multiplier $a$.
\end{lem}
\begin{proof}
Use $Z=f(A)$ and the corresponding inverse image lattice
$L$ as above. Here $f$ has finite kernel by ampleness. The
elementary divisors on $Z$ divide $a$, since $aL$
lies in $T$ and $T$ is self-dual for the original form.
More explicitly the dual $L^\sharp$ for $a\psi$ is
contained in $a^{-1}T$, so $aL^\sharp\subset L$.
The complementary polarization has the same kernel.
In an elementary basis of its integral homology lattice,
for each pair of divisor $d$ replace one vector by
$a/d$ times itself. The resulting sublattice has form
$a$ times a principal one and gives the desired finite
cover of the complement. For algebraic input the isogeny and polarization
are defined over $\alg$, by finite torsion descent and
rigidity of Hom. Taking the orthogonal sum proves the
lemma. The case $h=0$ uses the zero variety.
\end{proof}

\begin{rem}
The sharp lattices in Proposition~\ref{sc:local} do
occur here. Fix $A$ as above with $g\ge2$, enlarge its
integral lattice at one prime by the indicated hyperplane
and keep all other lattices fixed. The resulting quotient
$Z$ carries the polarization induced by multiplying the
original form by $\ell^{2s}$. It has type
$(1,\ldots,1,\ell^s)$. Glue to an elliptic curve
polarized by $\ell^s$ along an anti-isometry of the
polarization kernels. Indeed the graph is maximal isotropic,
so the sum polarization descends to a principal one and
both factors embed, as is also immediate on the
unimodular overlattice. The map from $A$ is primitive
by the same torsion test. This example asserts sharpness
for the transported lattice, without an upper bound on
the orbit of the resulting moduli point.
\end{rem}

\section{Uniform counts of primitive kernels}\label{sc:uniform}

Write $\mathcal A_j$ for the moduli space of principally
polarized $j$-folds. For the moment work over $\C$. Say that
a constructible set $V\subset\mathcal A_{g+h}$ \emph{misses
the generic $g$-fold} if for each positive integer $a$ the
projection to $\mathcal A_g$ of the incidence
\[
 B\in V,\qquad f:A\longrightarrow B,\qquad f^*\lambda_B=a\lambda_A
\]
has proper closure. For $V$ over $\alg$ this is equivalent to
excluding an isogeny factor generic over $\alg$ in $\mathcal A_g$.
Indeed a generic $A$ has geometric endomorphism ring $\Z$ and
so an induced polarization is a multiple of its principal one.
The fixed incidences are constructible by Lemma~\ref{sc:complete},
as explained below.

For $A$ with full symplectic Hodge group, let $\mathscr K_V(A,T)$
be the set of actual finite subgroups $\ker f\subset A(\C)$ of
the primitive maps \eqref{sc:cost} into members of $V$ with $a\le T$.
All maps are geometric. Distinct targets giving the same subgroup
are counted just once.

\begin{thm}\label{sc:uniform-thm}
Suppose $g\ge2$, $0\le h<g$, and $V$ misses the generic
$g$-fold. For all $\epsilon>0$ one has
\begin{equation}\label{sc:complex}
       \#\mathscr K_V(A,T)\ll_{V,g,\epsilon} T^\epsilon
                       \qquad(T\ge1)
\end{equation}
uniformly over the complex $A$ above. If $V$ is over $\alg$
and $A/k$ has $k\subset\alg$ and finite $I=I(A/k)$,
then
\begin{align}
  \#\mathscr K_V(A,\infty)&\ll_{V,g,\epsilon} I^\epsilon ,
                 \label{sc:leaves}\\
  c_{2g}(a)(a a_0)^{g-1/2}&\ll_{V,g,\epsilon} I^{1+\epsilon},
                 \label{sc:weighted}\\
                    a a_0&\ll_{V,g,\epsilon}
                            I^{\,2/(2g-1)+\epsilon}.
                 \label{sc:power}
\end{align}
Here $c_n(a)=\prod_{\ell\mid a}(1-\ell^{-n})/(1-\ell^{-1})$.
For bounded $I$ the possible $[A]$ giving any such incidence
lie in a fixed proper closed subset of $\mathcal A_g$.
The constants are ineffective.
\end{thm}

The qualitative specialization principle and strategy are due to
Tsimerman \cite[Theorems~2 and~8]{scTsi}. We separate the
geometric count from the Galois lower bound. In particular, in
\eqref{sc:complex} there is no requirement on a field of definition
and the bound counts all multipliers in a range together. A kernel
determines the transported lattice and hence its multiplier by
the elementary-divisor argument in Theorem~\ref{sc:orbit}.
Counting kernels is important when there are positive-dimensional
families of complements.

\subsection{Fixed incidence sets}
For use below, if $A/\C$ has full symplectic Hodge group then
$\End A=\Z$, and the rank-one Hom and primitivity arguments
above are valid on integral homology. The kernel is the quotient
of the transported lattice by the source lattice.
For each $a$ the correspondence formed by isogenies of
multiplier $a$ from a principally polarized product of
dimensions $g,h$ to a principally polarized $(g+h)$-fold
is algebraic and finite over $\mathcal A_g\times\mathcal A_h$.
Use level structure and the finite choices of maximal
isotropic subgroups of the $a$-torsion, then forget the
level. In particular the projection to $\mathcal A_g$
of its intersection with the condition $[B]\in V$ is
constructible. Its closure is proper by hypothesis.
Lemma~\ref{sc:complete} shows that this suffices for
the final assertion once \eqref{sc:power} is proved.

At a fixed level let $\mathcal H_j$ be Siegel space, with
$\pi_j$ its uniformization. We use the following consequence
of geometric Zilber--Pink. Let $V$ be smooth irreducible
and Hodge generic in $\mathcal A_N$. Write $D=\dim\mathcal A_N$.
There is a proper closed subset of $V$ containing all
positive-dimensional irreducible subvarieties $Y$ for
which
\begin{equation}\label{sc:atypical}
     \dim Y>\dim V+\dim W-D
\end{equation}
for some weakly special $W$ containing $Y$. This is the
Siegel case of Baldi--Klingler--Ullmo
\cite[Theorem~6.1]{scBKU}, as used in \cite[Theorem~4]{scTsi}.
For $\dim V>0$ the weakly special closure of $V$ is the
whole space. A proper positive-dimensional weakly special
subvariety for this simple adjoint datum lies in a proper
special subvariety. Thus the monodromic codimension of
$V$ is $D-\dim V$, and that of $Y$ is at most
$\dim W-\dim Y$. On the neat-level smooth piece
the period map is an immersion.
One can enlarge $Y$ to a component in the inverse
image of its weakly special closure, preserving the strict
inequality. In the dense case the entire base would have
to be atypical for its own datum or its adjoint generic
group would split, both impossible for the full Siegel
datum. Work on a smooth open at neat level and include
the boundary of that open in the exceptional locus.
Passing back down a finite map preserves the conclusion.

Denote the resulting proper exceptional set by $V_1$.
We may carry out the geometric induction entirely over $\C$.

\subsection{Special ambient data}
We prove the estimate by induction on $(h,\dim V)$ in
lexicographic order, decomposing constructible sets into
smooth irreducible locally closed pieces. Suppose first
that $V$ lies in a proper special subvariety and that it
contains a target as in the theorem. For a lift of this
target write the rational symplectic space as $E\perp F$,
with $E$ coming from the $A$-factor. The defining
connected group of the special datum contains
$\Sp(E)\times1$. Indeed the derived Hodge algebra
surjects onto $\mathfrak{sp}(E)$, and the simple summand
doing so acts trivially on $F$, by comparison of the
dimensions of $\mathfrak{sp}(E)$ and $\mathfrak{sp}(F)$.

Here is the block argument. Under $\Sp(E)$ the ambient
symplectic Lie algebra splits into
\[
       \mathfrak{sp}(E)\oplus(E\otimes F)
                                  \oplus\mathfrak{sp}(F).
\]
Ignoring scalar homotheties, the Lie algebra of the datum
has mixed part $E\otimes F_0$ for a rational subspace
$F_0\subset F$. This follows by complete reducibility,
since the three isotypic parts are distinct. Its
$\mathfrak{sp}(F)$ part preserves $F_0$ by the bracket.
If $F_0=F$, brackets of mixed elements with the same
$F$-vector and two $E$-vectors of pairing one supply
the rank-one generators of $\mathfrak{sp}(F)$, giving
the whole domain. Otherwise $E\oplus F_0$ is invariant
and symplectic, the latter because it is a sub-Hodge
structure at the chosen point. This gives a fixed rational
symplectic splitting throughout the datum, with larger
block of dimension $2(g+h')$ for some $0\le h'<h$.
If $h=0$ no proper special datum can occur.

Choose rational symplectic bases of the two invariant blocks
and clear denominators once. Every member of this special variety
is therefore the image of a product of these dimensions under
an isogeny of one fixed multiplier $q$. Indeed the resulting
sublattice has alternating form $q$ times the standard one, and
the varying complex structures preserve its rational splitting.
Take the constructible set of all first factors giving members
of $V$ under any such isogeny of multiplier $q$. It misses the
generic $g$-fold, since composition multiplies a fixed multiplier
by $q$. If $B$ contains $A$, a polarized inverse up to $q$ maps
it into the first factor because the second is too small.
For the primitive map $f'$ there, composition into $B$ is $sf$
with $s$ a nonzero integer, so
\[
                 q a'=s^2 a,\qquad
 K'=\ker f'\ \subset\ K''=[s]^{-1}\ker f,\qquad q K''\subset K'.
\]
Here the kernel of the product isogeny is killed by $q$, by
its polarized adjoint. In particular $q A[s]\subset K'$,
so $|s|$ divides $q$ by primitivity. Thus $a'\le qT$
when $a\le T$, and $K''/K'$ is a subgroup of
$(A/K')[q]$. There are boundedly many choices of this subgroup
and of $s$, independently of $A$. They recover $\ker f=[s]K''$.
The induction hypothesis in lower $h$ proves
\eqref{sc:complex} on this piece. This step controls the number
of possible kernels even if infinitely many complementary
factors occur.

\subsection{Counting in the Hodge generic case}
Now assume $V$ Hodge generic. A zero-dimensional $V$
can be treated by the same argument with empty exceptional
locus. Put $N=g+h$, $v=\dim V$, $b=\dim\mathcal A_h$
and $D=\dim\mathcal A_N$. Targets in $V_1$ have been
dealt with by induction.

If $v+b\ge D$ there are no remaining targets. Indeed
take the fixed rational symplectic similitude $M$ from
Lemma~\ref{sc:complete}, and lifts $x,z$ of the two
source factors. Near this pair the locus
\[
                     \pi_N(M(x'\oplus z'))\in V
\]
has dimension at least $\dim\mathcal A_g+b+v-D$
on each component through it, by the intersection
dimension inequality. Its projection to $\mathcal A_g$
lies in the proper closed set for this fixed multiplier.
Thus the fibre at $x$ has local dimension at least
$b+v-D+1$. Its image lies in the weakly special slice
given by the fixed first factor and varying second
factor, transported by $M$. This slice has dimension $b$.
Equivalently take the component of the algebraic intersection
with this slice containing the positive-dimensional germ. Its
dimension violates the
exclusion of \eqref{sc:atypical}. The argument is local
on the uniformizing spaces, so a finite stabilizer does
not affect dimensions.

Suppose $v+b<D$. Use standard Siegel fundamental sets
$\mathcal F_j$. For each remaining target $[B]$
with $a\le T$ choose
period representatives $y\in\mathcal F_N$ and
$z\in\mathcal F_h$ and a matrix
\[
      M\in\GSp_{2N}(\Q)^+,\qquad
      M(x\oplus z)=y,\qquad H(M)\ll_g a^{c(g)}
\]
where $x\in\mathcal F_g$ represents the fixed $A$ and
$H$ denotes maximum multiplicative height of the entries.
To see the last bound, take the integral matrix of the
polarized isogeny in the marked bases. It has determinant
$a^N$. The block fundamental sets fit in finitely many
rational translates of a Siegel set for the ambient
group by Orr \cite[Theorem~1.2]{scOrr}. Use the block
subgroup with common multiplier. The standard Cartan
involution preserves it, giving compatible maximal
compact subgroups as required by the corrected theorem.
Enlarge the ambient Siegel set to accommodate the target
fundamental set up to finitely many rational translates.
Thus his
Theorem~1.1 gives the asserted polynomial bound, after
the fixed changes of coordinates.

Use the definable family, parametrized by $x$, of pairs
$(M,y)$ satisfying this incidence with \emph{real}
positive similitudes and some $z\in\mathcal F_h$, with
$\pi_N(y)$ in $V$ outside the exceptional set. This
is definable in $\R_{\rm an,exp}$ by definability of
restricted Siegel uniformization \cite{scPS}. For
every $\delta>0$ the number of distinct $y$ just
selected is
\begin{equation}\label{sc:upper}
                             O_{V,g,\delta}(T^\delta).
\end{equation}
Otherwise Habegger--Pila \cite[Corollary~7.2]{scHP}
with height bound $O_g(T^{c(g)})$ and sufficiently
small counting exponent gives a continuous definable
arc in the family with semialgebraic first projection
and \emph{nonconstant} second projection. The matrix
coordinate ranges in a complex algebraic set of
dimension at most one. Thus the nonconstant period coordinate lies
in an algebraic set of dimension at most $b+1$ in the
compact dual. Indeed the action is algebraic there and
the varying second block uses only $b$ parameters.

Take a positive-dimensional analytic component of the
intersection of this algebraic set with
$\pi_N^{-1}(V)$ meeting the arc away from the excluded
locus. Such a component exists by local finiteness at
a nonisolated point of the arc. If $Y$ is the Zariski
closure of its projection relative to $V$ and $W$ the
smallest weakly special subvariety containing the
projection, Ax--Schanuel gives
\[
              (b+1)+\dim Y\ \ge\ 1+\dim W .
\]
This is the pure case of \cite[Theorem~3.5]{scGao}.
Equivalently apply \cite[Theorem~1.1]{scMPT} on the
minimal weakly special domain. In detail, locally lift
to a component of the preimage of $W$. Such a component
is a Hermitian symmetric subdomain with the constant
factor fixed, algebraic in the compact dual. Project
away the constant factor and apply the theorem to
the Zariski closures of the two coordinates on its
arithmetic quotient. This does not increase either
algebraic dimension. A smaller weakly special image
would contradict minimality of $W$.
Consequently $\dim Y\ge\dim W-b>\dim W+v-D$,
contrary to our exclusions. This proves \eqref{sc:upper}.
The nonconstant second projection is essential. Real
similitudes can vary while fixing a period point.

Taking one period matrix per distinct target suffices, since
the primitive kernel is uniquely determined by the polarized
target and the fixed source. This completes the geometric induction.

For the arithmetic assertion take a number field $k_0$ over
which $V$ is defined. The orbit under $G_{k k_0}$ of any kernel
of multiplier $a$ consists of kernels counted by
$\mathscr K_V(A,a)$. This applies also to targets over $\C$:
automorphisms of $\alg$ extend to $\C$, and geometric Hom groups
over algebraically closed fields are unchanged by algebraically
closed base extension. The index over $k k_0$ is at most
$[k_0:\Q]I$. By Theorem~\ref{sc:orbit} and \eqref{sc:complex},
\[
 c_{2g}(a)(a a_0)^{g-1/2}\ll_{V,g,\delta} I a^\delta
\]
for every $\delta>0$. First take any fixed
$0<\delta<g-1/2$ to bound $a$ by a fixed power of $I$ up
to a constant. Then use this bound with arbitrarily small
$\delta$ both here and in \eqref{sc:complex}. This proves
\eqref{sc:leaves}--\eqref{sc:power}. The finite union of
fixed-multiplier projection closures proves the last assertion
of Theorem~\ref{sc:uniform-thm}.
\qed

\begin{cor}\label{sc:curve}
For every $g\ge4$ and $I_0\ge1$ there is a proper closed
subset of $\mathcal A_g$ containing every $[A]$ with
$I(A/k)\le I_0$ over some $k\subset\alg$ that is a
geometric factor of a Jacobian of genus less than
\[
           \begin{cases}
                 7 &\text{if }g=4,\\
                 2g&\text{if }g\ge5 .
           \end{cases}
\]
\end{cor}
\begin{proof}
Apply Theorem~\ref{sc:uniform-thm} to each Torelli
locus. The generic exclusion is the genus bound of
Bardelli, Ciliberto and Verra \cite[Sections~1, 2 and~4]{pfBCV}
and Pirola \cite{scPir}. Existence of a target and
isogeny over $\C$ for an algebraic source implies
existence over $\alg$ by the fixed incidence sets.
\end{proof}

\section{Fourfolds and a cover of degree 765}
\label{sc:geom}

\subsection{A rational family}\label{sec:tr-fam}
For clarity we give the four-dimensional parameter
construction used in our work on powers of Pryms
\cite{scUJ}. The arithmetic argument of this paper
requires no graph obstruction. Let a marked tower
consist of a simply branched triple map $h:C\to\mathbf P^1$
of genus four with ordered marks $p,q$ over $0,\infty$
in unramified fibres, and a double cover of $C$ branched
at $p,q$. Keep the target coordinate, and take geometric
isomorphism classes of the double covers.

\begin{prop}\label{pr:tr-full}
There is a nonempty open $U_4$ of affine $24$-space
over $\Q$ carrying marked towers and their principally
polarized four-dimensional Pryms. The family dominates
a component of the marked space over $\C$ with
geometrically integral generic fibre. That component
dominates the space of the underlying double covers.
\end{prop}
\begin{proof}
We use the signed permutation construction of Lange and
Ortega \cite{scLO}. Here are details of the inverse
and of the parametrization. In a fibre of a tower the
three pairs have permutation group
$(\Z/2)^3\rtimes\mathfrak S_3\simeq
\mathfrak S_4\times\{\pm1\}$. Use the four choices of
one element per pair modulo simultaneous reversal, and
the product of the three signs. Reversal is the kernel
on four letters, with sign product $-1$. The action
on three pairs is that on partitions into two pairs
of the four letters. Geometrically the sign product gives the fixed
cover $z^2=t$ of the target, since at simple branch
values of $h$ the two interchanged pairs have equal
sign and the third is fixed pointwise.
On four letters the branch types are thus $(2,2)$
at $0,\infty$ and transpositions at twelve other values.
The group is $\mathfrak S_4$, since the action on
partitions is full and the group contains a nonidentity
element of the Klein four and hence its three conjugates.
Conversely take a primitive four-sheeted cover of this
type. Its action on partitions is transitive and
generated by transpositions. Over each partition take
the two parts and twist all the pairs by $z^2=t$.
A double transposition flips two pairs before twisting
and one afterwards. This recovers the marked tower.
Indeed the parts construction has trivial sign product,
as one checks on transpositions. These operations on
unbranched covers are inverse over $\C$, commute with
motion of the branch values, and extend by normalization.
Starting with a four-sheeted cover over $\Q$, the inverse
construction using this fixed twist gives a tower over $\Q$,
including the two unique marked branch points. This assertion
concerns existence of a rational model of the geometric tower.
A given rational model in the forward direction could have
sign cover $z^2=c t$ with a nonsquare constant $c$.

Take $E=\mathcal O(2)\oplus\mathcal O(3)^2$,
$F=\mathcal O(4)^2$ on $\mathbf P^1$ and two relative
conics on $\mathbf P(E)$ given by a map
$F\to\operatorname{Sym}^2E$, in the convention
$\pi_*\mathcal O(1)=E$. Write the conics as $R,S$ in
coordinates $x_1,x_2,x_3$. The degrees of the coefficients
of $x_1^2$, $x_1x_i$ and $x_ix_j$ for $i,j>1$ are
$0,1,2$, respectively. At both ends prescribe
\[
          S=aR+bL^2,\qquad b\ne0,\qquad L=x_1+ux_2+vx_3 ,
\]
with $R$ smooth and $L$ transverse. A pencil containing a
smooth conic contains at most one double line. Conversely
the two double points give this unique double line by
restriction to the smooth conic. The parameters are thus
recoverable on this open.

Vary the fourteen coefficients of $R$ freely, with
$R_{11}\ne0$. Vary $S_{11}$ and $b,u,v$ at each end
with $S_{11}$ common to both ends, solving for $a$.
Interpolate the other entries of $S$, leaving three
quadratic coefficients free. These are 24 rational
parameters. At any third point evaluation at the pair
of conics is submersive. For fixed $R,S_{11}$ the end
variations in $u,v$ allow arbitrary changes in the
linear entries there, and the remaining three entries
are free by interpolation. In the space of ordinary
conic pairs the bad locus beyond simple tangency has
codimension at least two. This follows by restricting
the second conic to a smooth first one, giving the
complete quartic system, and observing that simultaneous
singularity of the conics has codimension two.
Thus a general pair misses the bad locus off the ends
and meets the simple discriminant transversely there,
by generic smoothness applied to its inverse image over
the punctured line. At the ends each tangency point
avoids $(1:0:0)$, so a quadratic coefficient nonzero
in the evaluation functional can vary its first base
derivative while fixing both ends. The general complete
intersection is therefore smooth and finite flat of
degree four, with simple branching away from the ends.

For the projection $k:X\to\mathbf P^1$ of this
intersection, the Koszul resolution has successive
terms $\mathcal O(-4)\otimes\pi^*\det F$,
$\mathcal O(-2)\otimes\pi^*F$ and $\mathcal O$.
Relative duality gives $k_*\mathcal O_X/\mathcal O=E^\vee$.
In particular $X$ is connected of genus five. An
intermediate double cover could ramify only at the ends
and would contribute $\mathcal O(-1)$ to $E^\vee$,
which is impossible. This proves primitivity, and
Riemann--Hurwitz gives the twelve further branch values.

By adjunction $\omega_{X/\mathbf P^1}=\mathcal O_X(1)$.
The image of $E$ in $k_*\omega_{X/\mathbf P^1}$ is
the kernel of evaluation on the unit under duality.
Indeed the composition to $\mathcal O$ is zero by
positivity, the fibres span the plane generically, and
the two ranks and degrees agree. The bundle of quadratic
relations is $F$ by the resolution. Thus pairs for the
same cover form an open of an orbit under
$\operatorname{Aut}(E)\times\operatorname{Aut}(F)$.
These two groups are connected opens of vector spaces
of dimensions nine and four. A common scalar with its
square acts trivially. The fibres are geometrically
integral on a dense open and of dimension at most twelve.
The Hurwitz space has dimension twelve since the twelve
simple branch values are local coordinates, by the
classification of covers off the branch locus and the
unique local fillings. This proves dominance on a component.

On a genus-four curve with a base point free trigonal
pencil the canonical map embeds it in $\mathbf P^3$.
Indeed a degree-two map together with the degree-three
map would be birational onto a curve of bidegree $(2,3)$,
of arithmetic genus two. There is a unique canonical
quadric, by Riemann--Roch and B\'ezout. Each trigonal
pencil gives a ruling by its trisecants. Hence there are
at most two, and forgetting the ordered marks and the
triple map while retaining the double cover costs only
the one target scaling in dimension. The space of double
covers is irreducible of dimension eleven by the root
torsor argument of Lemma~\ref{lem:pf-pairings} below.
This gives the last dominance claim. The inverse on
four letters gives the marked tower over a rational
open. Its Prym is principally polarized over the base
since the induced homomorphism is twice a principal
polarization, whose half is unique.
\end{proof}

\subsection{The two ramified Prym maps in dimension four}
\label{sec:pf-geometry}

Use $\mathcal R_{g,r}$ for the space of double covers of a
smooth genus-$g$ curve with $r$ distinct unordered branch
points. Equivalently the data are the curve, the branch
divisor and a square root of its line bundle. We work
geometrically in characteristic zero. Put
\[
  S=\mathcal A_4,\qquad S_*=\{(A,\lambda,t):
       (A,\lambda)\in S,\ 0\ne t\in A[2]\},\qquad
  S^+=\mathcal A_4^{(1,2,2,2)} .
\]
Write $b:S_*\to S$ for the forgetful map and
$q:S_*\to S^+$ for the map sending a triple to
$(A/\langle t\rangle,\nu)$, where the quotient map $\pi$
satisfies $\pi^\vee\nu\pi=2\lambda$. Denote by
\[
  p:\mathcal R_{3,4}\longrightarrow S^+,\qquad
  h:\mathcal R_{4,2}\longrightarrow S
\]
the Prym maps, using half the induced polarization for $h$.
These definitions make sense over $\Q$. All assertions on
finite covers may be read over sufficiently small dense open
subsets of the indicated coarse spaces. In particular the
generic polarized automorphisms on the abelian side are
$\{\pm1\}$, which act trivially on two-torsion. The degree of
$b$ is $255$ and its geometric monodromy is $\Sp_8(\F_2)$
in its action on nonzero vectors, by the Siegel description.

\begin{lem}\label{lem:pf-pairings}
The map $p$ is dominant of degree three. The same holds for
$q$. The fibre product
\[
                   Y=S_*\times_{S^+}\mathcal R_{3,4}
\]
is geometrically integral after shrinking the base as
above. In particular its degree over $S$ is $765$ and
the pullback of $p$ to $S_*$ is a connected cubic cover.
Over $\mathcal R_{3,4}$ the pullback of $q$ is the cover
of the three partitions of the branch divisor into two
pairs. Its geometric monodromy there is $\mathfrak S_3$.
\end{lem}
\begin{proof}
The degree of $p$ is the theorem of Bardelli, Ciliberto and
Verra \cite[Theorem~5.11]{pfBCV}. Their proof also computes
the degree of $q$. We recall the latter computation to
identify the pullback. For $(P,\nu)$ in $S^+$ the dual
polarization $\nu^D=2\nu^{-1}$ of $P^\vee$ has type
$(1,1,1,2)$. The three choices over a general $(P,\nu)$
are the three nonzero elements in $\ker\nu^D$. In fact
$\nu^D=\pi\lambda^{-1}\pi^\vee$ for a lift as above, so
$\ker\pi^\vee\subset\ker\nu^D$. Conversely a line in
$\ker\nu^D$ is isotropic, and the quotient by it carries the
descended principal polarization. Dualizing the quotient
gives $\pi$, and $\ker\pi$ specifies $t$. Equivalently, on
complex lattices one adjoins the vector representing that
line, making the alternating form integral and unimodular.

Let $f:D\to C$ be a double cover with ramification points
$w_1,\dots,w_4$ and involution $\iota$. Let $i:P\to J(D)$
be the Prym inclusion and write $j=i^\vee\lambda_D$ for
the map to $P^\vee$, where $\lambda_D$ is the canonical
principal polarization. We have
\[
 \ker j=f^*J(C),\qquad ji=\nu,\qquad
                    i\nu^D j=1-\iota .
\]
Indeed the kernel is connected by duality and the orthogonal
complement of $P$ is $f^*J(C)$. The last equality holds on
the two complementary subvarieties. Consequently
\[
                  \alpha_{ab}=j([w_a-w_b])\in\ker\nu^D .
\]
For $a\ne b$ this element is nonzero. The natural
linearization of $\mathcal O_D(w_a-w_b)$ has sign $-1$
at $w_a,w_b$ and $+1$ at the other two fixed points,
as is seen in an anti-invariant local parameter. A pullback
has a linearization with constant sign there, and two
linearizations differ by a character since $D$ is proper
and connected. Thus $[w_a-w_b]$ cannot be a pullback.
Two different pairs sharing an index give different
elements by subtraction. There are only three nonzero
elements, so complementary pairs give the same element.
This gives the asserted functorial identification. In
particular relabelling the four points acts by the usual
quotient $\mathfrak S_4\to\mathfrak S_3$.

The space with all four points ordered and with the square
root retained is irreducible. Indeed the ordered configuration
space over the moduli of smooth genus-three curves is
irreducible. For a fixed curve, moving the first point
around loops avoiding the others gives the whole group
$H_1(C,\Z/2)$ on the root torsor by the Abel map and
multiplication by two on the Jacobian. Thus the finite
\'etale root space is connected on this smooth locus.
One may restrict throughout to curves with trivial
automorphism group. The ordering cover therefore has group
$\mathfrak S_4$, proving the claim about $\mathfrak S_3$.
In particular the degree-three cover of $\mathcal R_{3,4}$
is connected, which proves the assertion about the fibre
product. This also proves connectedness in the other
projection, without an assumption that two cubic extensions
are disjoint.
\end{proof}

\begin{lem}\label{lem:pf-regular}
The map $h$ is dominant with geometrically integral
generic fibre. For the family $U_4$ of
Proposition~\ref{pr:tr-full}, the extension
$\C(U_4)/\C(S)$ is a tower of regular extensions and
two extensions of degree at most two. Hence the cubic
of Lemma~\ref{lem:pf-pairings} remains irreducible after
pullback to $U_4$ with a nonzero two-torsion point marked.
More generally, if $G$ is the geometric permutation group
of $Y/S$, its subgroup obtained by pullback to $U_4$
contains $G^{(\infty)}$, the last term of the derived series.
\end{lem}
\begin{proof}
Frediani, Naranjo and Spelta \cite[\S7, Theorem~7.6]{pfFNS}
identify the general fibre of $h$ with a nonempty open
subset of the curve
\[
  \Gamma=\{l\in F(V):\ V\cdot\Pi=l+2r
       \text{ for some plane }\Pi\text{ and line }r\}
\]
on the Fano surface of a general smooth cubic threefold
$V$. In this description a general point of $S$ corresponds
birationally to $(V,\delta)$ with a discrete two-torsion
choice on the intermediate Jacobian. Lahoz, Naranjo and
Rojas \cite[Proposition~6.4(2)]{pfLNR} prove that this
residual-line curve is irreducible. In particular no
smoothness assertion for the whole curve $\Gamma$ is
needed. One can also use \cite[Proposition~6.3]{pfLNR}
directly. In the general fibre of the extended genus-five
Prym map the ramified boundary cuts out one irreducible
curve, and its open part with precisely one node on each
of the two irreducible curves identifies with the covers
in $\mathcal R_{4,2}$ by normalization. This proves the
geometric assertion, by constructibility of geometric
irreducibility of fibres and generic smoothness in
characteristic zero. In particular
$\C(\mathcal R_{4,2})/\C(S)$ is regular.

Order the two branch points, then choose a trigonal pencil
on the base curve. Each step has degree at most two.
Indeed a general genus-four curve in its canonical
embedding is a smooth $(3,3)$ curve on a smooth quadric.
The two rulings give the only trigonal pencils, since a
general divisor of a trigonal pencil spans a line by
geometric Riemann--Roch, and this trisecant is contained
in the quadric. Both projections are simply branched
for the general curve. A triple intersection with a fixed
ruling fibre at a prescribed point imposes three conditions
on the $(3,3)$ system and these points vary in dimension
two. The two marks have distinct images in unramified
fibres on a dense open. Choosing target coordinates
taking their images to $0,\infty$ adds a geometrically
integral $\Gm$-torsor. This is exactly the marked data
of Section~\ref{sec:tr-fam}. No ordering of the remaining
branch values is involved. The last extension, from these
data to $U_4$, is regular by Proposition~\ref{pr:tr-full}.
This proves the claimed tower.

After adding the nonzero two-torsion mark to the tower,
each field factor at a quadratic step still has degree
at most two, and a regular step stays regular. The
marked parameter space stays connected because its
initial degree $255$ is odd and each nonregular step
has degree at most two. A cubic field
remains a field at each step, since a reducible separable
cubic has a rational root. Finally a regular extension
does not change the group of any finite Galois extension,
and a quadratic step replaces it by a subgroup of index
at most two. Every perfect subgroup survives all the
steps, proving the last assertion.
\end{proof}

\begin{lem}\label{lem:pf-descent}
After shrinking $S$ over $\Q$, let $(A,\lambda)$ be
a principally polarized fourfold over a number field $k_0$
with moduli point in this open. A geometric point of the
degree-$765$ fibre $Y_A$ with field of definition $k$
over $k_0$ gives a smooth double cover $D\to C$ over $k$
of genera $7$ and $3$ and an isomorphism of its polarized
Prym with $(A_k/\langle t\rangle,\nu)$ over $k$.
In particular $J(D)$ contains an isogenous copy of $A_k$
over $k$. If the Galois action on the fibre is transitive,
one can take $[k:k_0]=765$.
\end{lem}
\begin{proof}
Shrink so that the finite covers in use are \'etale, the
polarized automorphisms of $A$ and all its indicated
quotients are just the signs, and all the genus-three base
curves in the fibre have trivial automorphism group. These
are general conditions. In the last case one excludes the
image of a proper closed locus under a generically finite
map, taking its closure. Then $t$ itself is $k$-rational
because the signs act trivially on it. The polarization
on $B=A_k/\langle t\rangle$ descends by uniqueness from
the pullback identity.

Choose a representative $f:D\to C$ of the given geometric
class and a polarized isomorphism $\varphi:P(f)\to B$
over an algebraic closure. The automorphism group of $f$
consists of the identity and the deck involution, acting
on its Prym as the two signs. For every $\sigma$ over $k$
an isomorphism $ {}^{\sigma}f\to f$ exists by the choice
of the point. Exactly one choice identifies
$ {}^{\sigma}\varphi$ with $\varphi$, since the two possible
discrepancies on $B$ are the signs. Uniqueness gives the
cocycle identity. All the data factor through a finite
Galois extension after enlargement. Effective descent for
projective curves and their morphisms gives the cover
over $k$ and descends the chosen Prym identification.
The genus follows from Riemann--Hurwitz, and the assertion
on the field follows by taking a point stabilizer.
\end{proof}

\subsection{Why solvable extensions do not separate the three choices}
\label{sc:perfect}
\begin{prop}\label{sc:trans}
Let $G$ be the geometric permutation group of $Y/S$
on a general fibre. Its perfect residual
$P=G^{(\infty)}$ acts transitively on all $765$ points.
\end{prop}
\begin{proof}
The action is transitive by Lemma~\ref{lem:pf-pairings}.
The induced action on the 255 blocks is the perfect
group $\Sp_8(\F_2)$. In particular $P$ is transitive
on the blocks. As $P$ is normal in $G$, all its orbits
have equal size. If there is more than one orbit, there
are three, each mapping bijectively to the block set.
The action on the three orbits would define a connected
cubic cover $T\to S$ on a dense open, with an isomorphism
\begin{equation}\label{sc:two-pull}
                  b^*T\simeq q^*\mathcal R_{3,4}
\end{equation}
there. This follows by sending each letter to its block
and its orbit.

Take normalizations over the whole Siegel modular
varieties, allowing ramification. In codimension one
the two Hecke projections $b,q$ are \'etale. To see
this, write the three spaces as quotients of Siegel
space by the groups preserving a principal lattice, the
enlarged lattice, and both, respectively. In genus four
noncentral stabilizers have fixed loci of codimension
at least two. Indeed the action on the tangent space is
a symmetric square of a unitary action. If at most one
product of two eigenvalues with repetition differs from
one, all eigenvalues are the same sign. The stabilizer
then acts by a central sign.

Consequently \eqref{sc:two-pull} identifies the lifts of
the divisorial branch supports to $\mathcal H_4$. Their
common closed analytic support is invariant under both
lattice groups. In a symplectic basis $e_i,f_i$ of the
principal lattice $\Lambda$, the enlarged lattice is
$\Lambda+\Z e_1/2$ with form doubled. Its group contains
the transvection in the $e_1$ direction of parameter
$1/2$ for the original form. The group generated together
with $\Sp_8(\Z)$ is dense in $\Sp_8(\R)$. Indeed in the
first plane the product
\[
        \begin{pmatrix}1&1/2\\0&1\end{pmatrix}
        \begin{pmatrix}1&0\\-1&1\end{pmatrix}
\]
is elliptic of infinite order, since its rational trace
$3/2$ is not an algebraic integer. The Lie algebra of
the closure is nonzero and invariant under $\Sp_8(\Z)$,
hence under $\Sp_8$ by Zariski density, and the Lie
algebra is simple. Density of the integral group in the
Zariski topology also follows by taking all powers of
integral transvections. The common branch support is
therefore empty by transitivity on Siegel space.

It follows that $T$ is \'etale off a subset of
codimension at least two. The corresponding open of
$\mathcal H_4$ is simply connected, since loops and
bounding discs can avoid analytic sets of complex
codimension at least two by transversality. Remove
also the noncentral stabilizers. We obtain a
transitive homomorphism $\Sp_8(\Z)\to\mathfrak S_3$,
which is impossible by perfection.

For completeness, integral primitive transvections
generate. In each coordinate plane they give the
Euclidean operations. They also give elementary
operations in the first half of a symplectic basis
with the inverse transpose in the second, by using
$T_{e_i+f_j}T_{e_i}^{-1}T_{f_j}^{-1}$ for $i\ne j$.
Hence they take any primitive vector to $e_1$.
The same cross operations using $e_1$ and a vector
in the other planes remove the other coordinates
of a partner, and $T_{e_1}$ then finishes the pair.
Continue on the complement. All primitive transvections
of parameter one are conjugate. For three distinct
vectors $u,v,w$ from a Lagrangian basis,
\[
       T_{u+v+w}T_uT_vT_w=T_{u+v}T_{u+w}T_{v+w}
\]
kills the common abelianized class. This proves
perfection and completes the proof.
\end{proof}

\begin{cor}\label{sc:joint}
Over the rational parameter space $U_4$, the geometric
image on integral homology modulo every integer $d$
is the full symplectic group. Its image on the degree-$765$
cover contains a transitive perfect subgroup.
\end{cor}
\begin{proof}
For the latter assertion apply Lemma~\ref{lem:pf-regular}.
For homology, on the coarse moduli space take level
frames modulo the common sign. The geometric action is
$\Sp_8(\Z/d)/\{\pm1\}$ by uniformization and surjectivity
of integral reduction, also obtained by the same elementary
operations over the local factors of $\Z/d$ and the
Chinese remainder theorem. This group is perfect. It
survives all the regular and quadratic steps in
Lemma~\ref{lem:pf-regular}. In the actual family the image
therefore generates the full group together with its centre
of scalar signs. A perfect group has no proper subgroup
with this property.
\end{proof}

\section{The exact cost of genus seven}
\label{sc:seven}

Shrink the open in $S$ used above as follows.
By Corollary~\ref{sc:curve} omit a proper closed subset
so that for $I(A/\Q)=1$ no curve of genus at most six
has a Jacobian containing $A$ geometrically. We can also
require that \emph{every} smooth curve of genus seven
providing such a Jacobian is a double cover of a
genus-three curve. Indeed remove from the genus-seven
Torelli locus the constructible image of $\mathcal R_{3,4}$
under the map taking the covering curve to its Jacobian.
The remainder misses the generic fourfold by
\cite[Theorem~3.1]{pfBCV}. An isogeny factor gives
a nonconstant map from the curve by duality. Apply
Theorem~\ref{sc:uniform-thm} to the remainder. These
exclusions may be made over $\Q$ by taking conjugates.

For $A/\Q$ in this open with full adelic image,
let $D$ be such a genus-seven curve and $Z\subset J(D)$
the $A$-isotypic factor. The double covering has four
branch points. Its Prym is precisely $Z$ since the
pullback of the base Jacobian has dimension three.
The induced polarization on $Z$ has type $(1,2,2,2)$.
Indeed pullback is injective for a branched double
cover (a nonzero kernel would give an unramified
double factor), and the polarization there is twice
principal. The two complementary kernels coincide.
The deck involution is unique since its rational
action on the Jacobian is $-1$ on $Z$ and $+1$ on
the complement, and automorphisms of a curve of genus
at least two act faithfully on its Jacobian.

\begin{lem}\label{sc:smallindex}
Let $k$ be a number field over which the polarized
moduli point of $J(D)$ is rational. If
$e(k)=[k\Q^{\rm sol}:\Q^{\rm sol}]<2187$, then the
primitive multiplier in \eqref{sc:cost} is two and
$k$ contains the field of a point of $Y_A$.
\end{lem}
\begin{proof}
Over $\Q^{\rm sol}$ the image on $A$ is
$\Sp_8(\widehat\Z)$ by perfection and the cyclotomic
multiplier. Thus the product of the local orbit sizes
of the lattice in Theorem~\ref{sc:orbit} is at most
$e(k)$. The local bound in Proposition~\ref{sc:local}
and $3^7=2187$ leave only $a=1,2,4$.

At two keep the Smith notation of Proposition~\ref{sc:local}.
Determinants of the alternating forms give
\[
                     4v_2(a)-\sum_{i=1}^8 b_i=3 .
\]
This excludes $a=1$. Put $s=b_8\le v_2(a)$. Each of the
subspaces
\[
                (2^j L\cap T)\bmod 2T\qquad (1\le j\le s)
\]
is nonzero and proper and has dimension
$\#\{i:b_i\ge j\}$. Its orbit under $\Sp_8(\F_2)$ has
size less than $2187$. Hence each is a line or a hyperplane.
Here are the counts. An isotropic subspace of dimension
$r=2,3,4$ has orbit size
$\prod_{a=0}^{r-1}(2^{8-2a}-1)/(2^{r-a}-1)$
by counting ordered bases, with minimum $2295$.
A proper nonzero nondegenerate subspace of dimension
$2r$ in a $2u$-space has orbit
\[
       2^{2r(u-r)}
       \prod_{i=1}^r\frac{2^{2(u-r+i)}-1}{2^{2i}-1}
\]
by symplectic completion. For $u=4$ the minimum is
$5440$. For a subspace with nonzero radical first
count its radical. If this is a line and the subspace
is neither that line nor its orthogonal, also count a
proper nonzero nondegenerate subspace for $u=3$ in the
quotient. The product is at least $255\cdot336$.

For $a=4$ the sum of the $b_i$ would be five.
But this sum is the sum of at most two dimensions
in $\{1,7\}$. Thus $a=2$ and the sum is one. In particular
$Z=A/\langle t\rangle$ with the specified polarization.
Galois over $k$ preserves this point $t$ by uniqueness
up to sign of the primitive map. By Torelli the curve
class is fixed and so is the double cover by uniqueness
of the involution. This gives the point of $Y_A$ over
$k$, with no need for a curve model over $k$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{sc:main}]
Use Proposition~\ref{pr:tr-full} and shrink to the
nonempty open specified above. The generic full
geometric image of Corollary~\ref{sc:joint} and the
cyclotomic multiplier give the full adelic arithmetic
image. By Landesman--Swaminathan--Tao--Xu
\cite[Theorem~1.1]{scLSTX}, a set of height density
one in $U_4(\Q)$ therefore has full adelic image.
Their commutator index is one by perfection of the
symplectic group. Use projective height in the given
affine coordinates. Intersect with the Hilbert set
where the arithmetic permutation image of $Y$ equals
the generic one, also of density one by quantitative
Hilbert irreducibility \cite{scHIT}. By
Corollary~\ref{sc:joint} this image contains a perfect
subgroup transitive on the entire fibre, which thus
remains transitive over $\Q^{\rm sol}$. The moduli image
of the retained set is Zariski dense by dominance.
There are infinitely many geometric isogeny classes.
Indeed for two full-image fourfolds an isogeny would
give a primitive homomorphism whose transported lattice
is invariant under the whole symplectic group, hence
equal to the original by primitivity and reduction
modulo each prime. Its multiplier is one by the
principal target polarization. Distinct moduli points
therefore suffice.

Lemma~\ref{lem:pf-descent} gives a genus-seven curve
over a field $k$ with $[k:\Q]=e(k)=765$. Smaller
geometric genus is excluded even for products by
simplicity. For $e(k)<2187$, Lemma~\ref{sc:smallindex}
gives necessity of containing a point field. Conversely
the descent lemma gives sufficiency, even with the
isogeny factor over $k$ itself. The conclusion for
products follows since at total genus at most seven a
nonzero factor must already occur on a single curve
of genus seven.
Finally the original double cover of the genus-four
curve has genus eight and its Jacobian contains $A$
over $\Q$. This proves all the minima.
\end{proof}

\begin{rem}
The finite-cover condition can be imposed in the
simultaneous construction of \cite{scUJ} on the same
points. First shrink the parameter space. The passage
to a general line there preserves the geometric
fundamental group image, and a further cover of the
line branched away from its punctures preserves it
again. To force the arithmetic permutation image
at the rational parameters one uses the same finite
coset covers as for a fixed torsion level. A
geometrically disconnected connected quotient has no
rational points. For a geometrically connected quotient
of degree $d\ge2$ and compactified genus $c$, pullback
along the change of variable of degree $r\ge3$ gives
compactified genus $rc+(r-1)(d-1)\ge2$, by disjoint
branch loci. Thus only finitely many labels per line
must be added to the deleted sets by Faltings' theorem
\cite{scFal}. Make this enlargement before choosing the
common source set. This observation uses the simultaneous
construction only for that further assertion.
\end{rem}

\section{All realizations up to a prescribed field degree}
\label{sc:all}

We give a finite description over any preassigned range.
Let $(T,\psi)$ be the standard rank-eight integral
symplectic lattice. A pair $(a,L)$ is admissible when
$a$ is positive integral,
\[
 T\subset L\subset a^{-1}T,\qquad
 \ell^{-1}T\not\subset L\text{ for every prime }\ell,\qquad
                (L,a\psi)\text{ has type }(1,2,2,2).
\]
Write $O$ for a symplectic orbit of such lattices at
fixed $a$, $d_O=|O|$. Integral and adelic symplectic
orbits agree by finite reduction. On marking $A[a]$
symplectically over $\C$, each such lattice gives a
quotient of $A$ by the subgroup $L/T$, polarized by
the indicated form. On the rational moduli space
multipliers can permute the orbits, so in general we
keep the union of their translates. Denote by $\widetilde O$ the corresponding
similitude orbit.

\begin{thm}\label{sc:range}
Fix an arbitrary bound $D_0\ge765$ \emph{before} choosing
the parameters. On a density-one subset in
Theorem~\ref{sc:main} the following hold.
\begin{enumerate}
\item For every admissible orbit with $3d_O\le D_0$,
there are exactly three genus-seven curve classes
per lattice. For each such class its field of moduli
$F$ over $\Q$ is a field of definition, even with a
surjection of its Jacobian to $A$ up to isogeny. One has
\[
                 [F:\Q]=3|\widetilde O|,\qquad e(F)=3d_O .
\]
Different letters describe different geometric curve
classes. The same statements hold, if desired, for any
additional prescribed finite list of admissible orbits.
\item Simultaneously for every number field $k$ with
$e(k)\le D_0$, these are all possibilities. One has
$\gamma_k(A)=7$ precisely if $k$ contains one of the
point fields with $3d_O\le e(k)$. In particular
$765\mid e(k)$ whenever $\gamma_k(A)=7$ in this range.
\end{enumerate}
The finite list is determined by elementary divisors
and finite group orbits, with $aa_0\le(D_0/3)^{2/7}$ for the orbits satisfying
$3d_O\le D_0$. This bound does not concern any extra
orbits specified separately.
\end{thm}

\subsection{A simple branch of the cubic}
\label{sc:fold}

We need divisorial inertia for the function field extension of
$p:\mathcal R_{3,4}\to S^+$. A zero of the differential
alone would allow contraction of the critical divisor.
We verify the transverse second derivative.

\begin{lem}\label{sc:fold-lemma}
The cubic $p$ has a transposition as local monodromy about
an interior divisor of $S^+$. Its geometric monodromy group
is $\mathfrak S_3$.
\end{lem}

\begin{proof}
Take a general plane quartic $C$, two general points $x_1,x_2$,
$E=\mathcal O_C(x_1+x_2)$ with section $s$ cutting them out,
and a general $b\in H^0(E^2)$. The divisor $B=(b)_0$ is
reduced and misses both points. Indeed $h^0(E^2)=2$,
and $h^0(E^2(-x_i))=1$ since the tangent at the other
point misses $x_i$. There is no double base point since
$C$ is nonhyperelliptic. Write $K=\omega_C$. On a local
period chart the codifferential of $p$ is multiplication
\cite[pp.~122--123]{pfBCV}
\[
 \mu:\operatorname{Sym}^2 H^0(KE)\longrightarrow
 H^0(K^2E^2)=H^0(K^2(B)).
\]
The last identification divides by $b$. We use deformation
spaces here. The general $C$ has no automorphisms, and
the deck involution acts trivially on the source chart.

Choose coordinates $z_i$ at $x_i$ and frames $e_i$ with
$e_i^2=b$. Locally write
\[
 s=z_i A_i(z_i)e_i,\qquad
 \eta=B_i(z_i)\,dz_i/e_i,\qquad
 0\ne\eta\in H^0(KE^{-1}).
\]
In expressions without arguments $A_i,B_i$ denote the values
at zero. The canonical line through $x_1,x_2$ is transverse
at both, so $A_iB_i\ne0$. The differential $\eta b/s$ has
residues $B_i/A_i$ at the two points and no other poles.
Choose $\omega\in H^0(KE)$ so that $\omega/s$ has residues
$\rho_1=1,\rho_2=-1$. Then
$H^0(KE)=\C\omega\oplus sH^0(K)$.
Products are killed by the nonzero functional
\[
  \ell(\tau)=\sum_i \rho_i A_i^{-2}
       \left.\frac{\tau}{b\,dz_i^2}\right|_{x_i}.
\]
The evaluations are independent by degree. The product
$\operatorname{Sym}^2 H^0(K)\to H^0(K^2)$ is an
isomorphism since the plane quartic lies on no conic.
Any quadratic relation has zero coefficient at $\omega^2$
by evaluation. The linear term in $\omega$ must be
$\omega s\kappa$ with $\kappa$ vanishing at both points,
by taking first derivatives there. Thus the kernel has
dimension one and its generator is
\[
              Q=\omega\cdot s^2\eta-Q_0,\qquad
              Q_0\in\operatorname{Sym}^2(sH^0(K)),
\]
where $Q_0$ represents the same product. Both spaces for
$\mu$ have dimension ten, so $\ell$ spans the kernel of
the differential.

Realize this tangent direction by gluing the discs to the
complement to first order via
$u_i=z_i+\epsilon c_i/z_i$, $c_i=\rho_i A_i^{-2}$,
$\epsilon^2=0$, with $u_i$ the outside coordinate.
Keep the branch section fixed on the complement and glue
the frames squaring to it. Indeed the \v Cech vector fields
$(c_i/z_i)\partial_{z_i}$ pair by residues with
$H^0(K^2(B))$ as $\ell$, up to a common choice of sign.
Lift the sections of $KE$ to first order, possible since
$H^1(KE)=0$. For $s^2\eta$ we can keep its expression on
the complement unchanged. In the disc its coefficient in
$dz_i\,e_i$ acquires the first-order term
\[
                 c_i\big(z_i A_i(z_i)^2B_i(z_i)\big)' ,
\]
which is regular, by pulling back its double zero.
Here only the section of $KE$ is lifted. No deformation
of $s$ or $\eta$ separately is required.
The first-order product of the lifted relation $Q$ is a
global section $\tau$ of $K^2E^2$, its constant term being
zero. At $x_i$ all contributions vanish except that of
$\omega$ times the displayed term. Hence
\[
 \ell(\tau)=\sum_i \rho_i A_i^{-2}
       (\rho_i A_i)c_i A_i^2 B_i
     =B_1/A_1-B_2/A_2\ne0 .
\]
Changes of lifts add elements of the image of $\mu$.
This computes the intrinsic second derivative from the
kernel direction to the cokernel of the differential.
In coordinates in which the first nine components are
parameters, the last component has nonzero second derivative
in the remaining variable. The critical divisor is therefore
smooth locally, maps onto a divisor and has simple ramification
there by the analytic implicit function theorem.

The target stabilizers other than the signs occur in
codimension at least two by the tangent calculation above.
Thus this local computation also gives simple ramification
on coarse spaces at the general point of the image divisor.
The associated valuation of the cubic field has ramification
index two. It gives transposition inertia in the normalization,
irrespective of the omission of any boundary points in the
open cover space. Transitivity and the degree three finish
the proof.
\end{proof}

\subsection{Passage to the marking covers}
The branch just exhibited gives transitivity for every marked
quotient, with a common proof for all lattice types.

Thus the connected cubic remains connected under any
finite change of base from a congruence subgroup of the
lattice group on $S^+$. Indeed a split-off letter in
a cubic would put its cubic field inside an extension
unramified in codimension one, impossible by the branch
just proved. Such congruence covers are unramified in
codimension one by the tangent-space calculation above.

Fix an orbit $O$ and a representative $L$. The marking
cover of $S$ has group on the uniformizing space
$\Sp(T)\cap\Sp(L)$, a congruence subgroup of both
groups. Here $\Sp(L)$ preserves the given alternating
form on the rational space and the lattice $L$.
The two maps to $S$ and to $S^+$ are induced by the
identity on Siegel space, using $a\psi$ on $L$.
This interpretation also follows algebraically by
parametrizing subgroups of finite torsion and taking
the polarized quotient. The pullback of $p$ to the
marking cover is therefore connected.

The proof of Proposition~\ref{sc:trans} now gives
perfect-residual transitivity on the $3d_O$ letters
once we check density of the group generated by
$\Sp(T)$ and $\Sp(L)$. Take an elementary basis in $L$
with pairings $1,2,2,2$ for $a\psi$. The transvections
adding one member of a pair to the other are in
$\Sp(L)$. If all preserved $T$, the two matrix units
in each plane and their products would preserve $T$.
Thus $T$ would be the sum of four plane lattices, each
a rational scalar multiple of the span of its two basis
vectors. Self-duality for $\psi$ would make both $a$
and $a/2$ rational squares. Hence at least one of these
transvections is nonintegral. Write it along a primitive
vector of $T$, conjugate by $\Sp(T)$, and subtract an
integral parameter in that direction. This yields the
first-plane transvection of rational parameter strictly
between zero and one used in Proposition~\ref{sc:trans},
with $1/2$ replaced by this parameter. The same trace
argument gives density.

\begin{proof}[Proof of Theorem~\ref{sc:range}]
For the construction start with \emph{all} $O$ with
$d_O\le D_0$, before dividing by three, and add all
the prescribed orbits and their similitude translates.
This list is finite by Proposition~\ref{sc:local}.
Discard the images of the bad loci in all the finite
correspondences so that the fibres of the Prym maps
under consideration have exactly the three indicated
points, with the automorphisms used in
Lemma~\ref{lem:pf-descent}. This is possible since both
projections of each Hecke correspondence are dominant
and generically finite. In particular one excludes the
images of the complements of the finite \'etale charts
in the actual cover moduli spaces. These images have
strictly smaller dimension. We also impose the generic
exclusions used in Section~\ref{sc:seven}.

Pull back the whole finite set of correspondences to
$U_4$. Its arithmetic permutation representation is
defined over $\Q$ since the union is stable under all
multipliers. For each geometric orbit its geometric image
contains the transitive perfect residual obtained above,
by Lemma~\ref{lem:pf-regular}. More explicitly the
perfect residual of the simultaneous geometric image
surjects onto the perfect residual of each projection,
since derived groups commute with surjections.
Apply Hilbert irreducibility to this \emph{one} finite
representation and intersect with the full adelic set.
Over $\Q^{\rm sol}$ every perfect subgroup survives and
the actions on the lattices are symplectic. Over $\Q$
one has the whole similitude orbit on the lattices. These
facts give the stated degrees on the letters.

Each curve determines its involution uniquely as in
Section~\ref{sc:seven}, hence its polarized Prym. For
a given Prym the primitive map from $A$ is unique up to
sign. In particular it recovers the lattice as well as
the multiplier. Conversely, the indicated map to a
quotient from an admissible lattice is primitive by
the exclusion of $\ell^{-1}T$. This proves injectivity
on the letters and identifies the field of moduli.
The subgroup of $A[a]$ and the quotient with its
polarization are defined over that field. The descent
argument of Lemma~\ref{lem:pf-descent}, with this
quotient in place of $A/\langle t\rangle$, yields a
model and an inclusion up to isogeny there. Duality
gives the surjection.

Any realization with $e(k)\le D_0$ determines an
admissible lattice whose symplectic orbit size divides
$e(k)$ by full image over $\Q^{\rm sol}$ and the
uniqueness of the primitive map up to sign.
Thus it already occurs on the initial list. The point
field must lie in $k$, so $3d_O$ divides $e(k)$ as
claimed. Finally the sum of the dimensions in the
filtration in Lemma~\ref{sc:smallindex} is $4v_2(a)-3$,
an odd number. At least one subspace has odd dimension,
hence has nonzero isotropic radical. The orbit maps
equivariantly onto the orbit of this radical. For
dimensions $1,2,3,4$ the isotropic counts are
$255,5355,11475,2295$, all divisible by $255$.
This proves the last assertion.
\end{proof}

\section{All geometric quotients at once}
\label{sc:infinite}

The preceding finite specialization statements have a
different, simultaneous companion. No field degree bound
is imposed in the following result. We retain the arithmetic
permutation assertions of Theorem~\ref{sc:range} only in its
prescribed range.

\begin{thm}\label{th:allpoints}
After deleting a fixed proper closed locus in $S$,
for every $A/\Q$ of full adelic image in the remaining open,
the geometric genus-seven curves $D$ with $J(D)$ admitting
$A$ as a quotient are partitioned into triples indexed by
\emph{all} admissible lattices $(a,L)$. Different letters
give nonisomorphic curves. The field of moduli $F_D$ of
each curve is a field of definition with a surjection
$J(D)\to A$ up to isogeny. If $K_L$ is the field of the
subgroup $L/T\subset A[a]$, then
\[
       K_L\subseteq F_D,\quad
       [F_D:K_L]\in\{1,2,3\},\qquad
       [K_L:\Q]=|\widetilde O|,\quad e(K_L)=d_O .
\]
In particular $255\mid e(F_D)$ for every such $D$, with no
restriction on $F_D$.
\end{thm}
\begin{proof}
Let $Z^+\subset S^+$ be a proper closed exceptional set
over $\alg$ outside which every fibre of $p$ consists of
exactly three geometric covers, with the automorphism
groups required in Lemma~\ref{lem:pf-descent}. Exclude
also the images of any discarded lower-dimensional
strata on the source. The essential observation is that
this single open condition can be imposed on \emph{every}
isogenous quotient. Indeed take the closure $Z$ in $S$
of $b(q^{-1}Z^+)$. It is proper by finiteness of the
two Hecke projections. Every point of $Z^+$ is isogenous
to a point of $Z$, by the dual polarization description.
A proper closed subset of $S$ misses the generic fourfold
in the sense of Theorem~\ref{sc:uniform-thm} with $h=0$:
an isogeny between principally polarized fourfolds with
generic source has scalar pullback, and each fixed
multiplier gives a finite correspondence in both
directions. Apply that theorem once to $Z$ with $I=1$
and remove the resulting proper closed locus, together
with the exclusions of Section~\ref{sc:seven}. Taking a
finite union of conjugates gives an open over $\Q$.

Every admissible quotient of $A$ now lies in the good
chart of $p$. Conversely each genus-seven curve gives
the unique double cover and primitive quotient described
above. These assertions work also over $\C$: the unique
isotypic part is a polarized quotient of $A$ by finite
torsion, hence algebraic, and its Prym fibre is finite.
The recovery and descent arguments in the proof of
Theorem~\ref{sc:range} apply to each letter without any
Hilbert irreducibility assertion. In particular the
subgroup is recovered from the curve class, and the
stabilizer of the subgroup permutes its three letters.
The orbit sizes of the subgroup follow from the full
image, and the isotropic radical gives the last assertion.
\end{proof}

\begin{rem}
At a fixed source, the three geometric points above a
lattice need not a priori form one Galois orbit over
$K_L$. Replacing the last theorem by simultaneous cubic
irreducibility for infinitely many lattices would require
a further arithmetic argument.
\end{rem}

\subsection{Counting by degree}
\label{sec:counting}

For each geometric curve in Theorem~\ref{th:allpoints}
count its isomorphism class once, keeping conjugate but
nonisomorphic curves distinct. Write $P_A(X)$ for the count
with $[K_L:\Q]\le X$ and $N_A(X)$ for the count with
$[F_D:\Q]\le X$. Denote the corresponding counts of
Galois orbits by $\overline P_A(X),\overline N_A(X)$.

\begin{thm}\label{sc:asymp}
There is an absolute constant $C>0$, given by a convergent
Euler product, such that
\[
       P_A(X)\sim \frac C3 X^{9/8},\qquad
       N_A(X)\asymp X^{9/8},\qquad
       \overline P_A(X)\asymp\overline N_A(X)\asymp X^{1/8}.
\]
In fact the number of orbits of the underlying polarized
Prym quotients of degree at most $X$ is asymptotic to
$C X^{1/8}$. All estimates are uniform in the indicated
fourfolds. The assertions also hold after replacing both
degrees by $e$ and counting orbits over $\Q^{\rm sol}$,
with the symplectic version of the constant.
\end{thm}

\begin{proof}
A polarized quotient determines its primitive lattice by
the rank-one Hom argument. Count the lattice orbits first.
At each prime $p$ use $\GSp_8(\Z_p)$, or $\Sp_8(\Z_p)$
in the variant. The admissibility conditions are local,
with a unit rescaling having no effect. The global orbit
size is the product of the local sizes. Write $d(o)$ for
a local orbit size, recording $m=v_p(a)$ as part of the
datum $o$. We shall prove
\begin{equation}\label{eq:orbitEuler}
 C=\prod_p\left((1-p^{-1})\sum_{o\ {\rm at}\ p} d(o)^{-1/8}\right).
\end{equation}
The factor at two includes no trivial lattice.

Here are the local estimates. For $p$ odd the scaled
pairing $p^m\psi$ is unimodular on $L_p$. There are
$O((m+1)^4)$ possible orbits. Indeed one can choose
a symplectic basis of $T_p$ in which $L_p$ is diagonal
with exponents in pairs $b,m-b$, with $0\le b\le m$.
To verify this, if $c$ is the smallest elementary exponent,
replace $L_p$ by $p^c L_p$ and $m$ by $m-2c$. The new
lattice contains $T_p$, so the new exponent of the form
is nonnegative by integrality. The extreme exponents are
now zero and $m-2c$, by self-duality (the multiset is
reflected by $b\mapsto m-2c-b$). A primitive vector of
$T_p$ divided by the maximal denominator and a partner
in $T_p$ split off a plane unimodular for the scaled
pairing. Continue on the orthogonal complement.
At two take a self-dual overlattice for the scaled form
by adjoining a Lagrangian of the kernel of type
$(1,2,2,2)$. Its index over $L_2$ is eight. It contains
$T_2$, so the same count applies to these overlattices.
Each has only a bounded number of sublattices of index
eight. Thus the polynomial count also holds at two.
By Proposition~\ref{sc:local}, always
$d(o)\ge p^{7\lceil m/2\rceil}$.

At an odd prime $m=0$ gives the trivial orbit. For $m=1$
one chooses a Lagrangian modulo $p$, with orbit size
$\prod_{j=1}^4(p^j+1)\ge p^{10}$. For $m=2$ the number
$r$ of exponents equal to two is positive by primitivity
and self-duality. The leading space of dimension $r$ is
isotropic. For $r=2,3,4$ its orbit already has size
at least $p^{10}$, by the isotropic count in
Lemma~\ref{sc:smallindex} with $p$ in place of two.

For $m=2,r=1$ there is one orbit, with
\[
          d_p=p\frac{p^8-1}{p-1}=p^8 a_p,\qquad
          a_p=1+p^{-1}+\cdots+p^{-7}.
\]
Indeed choose the leading line $\langle u\rangle$
modulo $p$. The first layer must be its perpendicular.
Dividing a lift of $u$ by $p^2$ gives the lattice after
the first layer is added. Lifts differ by $p$ times
a vector modulo that perpendicular, giving exactly $p$
choices. Each works since the scaled form is integral
with unit determinant, and the diagonalization above
gives transitivity.

Call this the distinguished orbit at $p$. The sum of
$d(o)^{-1/8}$ over all nontrivial, nondistinguished
orbits at an odd $p$ is $O(p^{-10/8})$. For $m\ge3$ use
the polynomial count and $7\lceil m/2\rceil\ge14$.
This proves absolute convergence of the normalized
product in \eqref{eq:orbitEuler} and positivity.

For clarity we give the summation argument. Separate
the global data into a tuple $h$ consisting of the
choice at two and the finitely many nontrivial
nondistinguished choices, and a squarefree integer
$n$ supported at primes outside the support $S_h$
of $h$. Write $d_h$ for the product of the orbit
sizes in $h$. Then $\sum_h d_h^{-1/8}<\infty$.
For fixed $h$ the bound on $n$ is
\[
    n\prod_{p\mid n}a_p^{1/8}\le Y=(X/d_h)^{1/8}.
\]
The number of such $n$ divided by $Y$ tends to
\[
     \prod_{p\in S_h}(1-p^{-1})
           \prod_{p\notin S_h}(1-p^{-1})(1+a_p^{-1/8}/p).
\]
Indeed, with conditions and factors only up to $z$
containing $S_h$, this follows by counting residue
classes modulo $\prod_{p\le z}p^2$. The fraction lost
to larger squares is at most $\sum_{p>z}p^{-2}$. The sum
over $n\le Y$ of the logarithms of the omitted factors
is $O(Y\sum_{p>z}p^{-2})$. For fixed $\delta>0$ we
may therefore replace $Y$ by $Ye^{-\delta}$ in the
truncated lower count and subtract
$O((1+\delta^{-1})Y\sum_{p>z}p^{-2})$. Let $Y$, then
$z$, tend to infinity and then $\delta$ to zero.

The trivial upper bound $Y$ permits summation over $h$
by dominated convergence. Expanding the product gives
exactly \eqref{eq:orbitEuler} and the asserted orbit
asymptotic. Partial summation, weighting each orbit
by its size, yields $(C/9)X^{9/8}$ asymptotically for
the number of lattices. Each gives three curves. Finally
\[
                  P_A(X/3)\le N_A(X)\le P_A(X),
\]
and between one and three curve orbits lie over each
lattice orbit. These comparisons prove the other
assertions without any independence hypothesis on
different specializations.
\end{proof}

\section{The first two orbits and the cost of a tower}
\label{sec:tower}

The next two results use Theorem~\ref{sc:range} only for
$D_0=42840$. In particular they do not need the stronger
independence assertions for different cubic covers.
All fields in this section are algebraic subfields of $\alg$.

\begin{lem}\label{tw:gap}
The only admissible symplectic orbits of size less than
$16384$ have sizes $255$ and $11475$. There is exactly one
of each. Both are also similitude orbits.
\end{lem}
\begin{proof}
The odd determinant defect at two forces a nonzero
isotropic radical as at the end of the proof of
Theorem~\ref{sc:range}. Thus the local size at two is
at least $255$. Any odd prime in $a$ adds a factor at
least $3^7$ by Proposition~\ref{sc:local}. At two an
exponent at least three gives at least $2^{14}$ already.
Multiplier two gives precisely the orbit of lines.

For $a=4$ put $U_j=(2^j L\cap T)\bmod 2T$ for $j=1,2$
and $r_j=\dim U_j$. Then $U_2$ is in the radical of
$U_1$ by integrality of $4\psi$ on $L$. The identity
$r_1+r_2=5$ leaves three cases.
If $(r_1,r_2)=(5,0)$, then $L=T+\frac12\widetilde U_1$,
where the tilde denotes the full inverse image.
The rank of $4\psi$ on $L/2L$ equals that of $\psi$
on $U_1$, hence is two. Thus $U_1=R^\perp$ for a
totally isotropic three-space $R$. Conversely each such
$R$ works, by taking $R$ to be the span of three elements
of a symplectic half-basis. This gives $11475$ choices.
In the case $(4,1)$ the radical of $U_1$ has dimension
four or two. In the former case the flag has orbit size
$2295\cdot15$. In the latter, for each of $5355$ radicals
there are $20$ choices of a nondegenerate two-plane in
its four-dimensional symplectic quotient. Finally in
case $(3,2)$ the three-space is totally isotropic and the
flag has orbit size $11475\cdot7$. All counts use
symplectic completion. In the last two cases the lattice
orbit surjects onto the flag orbit, giving the exclusion.
\end{proof}

Fix a Galois extension $K/\Q$ with
$\rho_A(G_K)\supseteq\Sp_8(\widehat\Z)$. In the
following proofs all such $K$ work on the same
density-one set. The image over $K\Q^{\rm sol}$ is
the full symplectic group. Indeed passing to a prosolvable
extension retains every closed perfect subgroup, as is
seen on finite quotients, and the multiplier becomes trivial.
The image on each of the two sets of $3d_O$ letters above
remains transitive. The subgroup over $K\Q^{\rm sol}$
is normal in that over $\Q^{\rm sol}$ and is transitive
on the lattices. If intransitive on the letters it would
have three orbits of size $d_O$. The action on these
orbits kills the transitive perfect subgroup over
$\Q^{\rm sol}$, a contradiction.

It follows that the two smallest degrees over $K$ of
the fields of moduli of individual realizing curves of
genus seven are
\[
                      765,\qquad 34425 .
\]
Both are fields of definition with a map to $A$ up to
isogeny. Indeed if $L/K$ is any finite extension giving
a curve with $[L:K]\le42840$, its lattice has
$d_O\le42840$ by restriction to $K\Q^{\rm sol}$. So it
occurs on the initial list in Theorem~\ref{sc:range}.
For every orbit on that list the same normality argument
over $K\Q^{\rm sol}$ applies separately to its geometric
letters. Consequently
\[
  3d_O\mid [L\Q^{\rm sol}:K\Q^{\rm sol}]\mid [L:K] .
\]
The second divisibility uses normality. Thus $d_O<16384$,
and the two surviving orbits have exactly the indicated
point degrees over $K$. They give the only possibilities
in this range, and a curve exists precisely when $L$
contains a point field. These statements concern
relative degrees of individual curve classes. A field
containing many such classes need not be a point field.
For infinite $K$ the same descent follows by adjoining
the number field of the letter to $K$.

Write $m_K(b)$ for the least $[L:K]$ over all finite towers
\[
 K=K_0\subset K_1\subset\cdots\subset K_s=L,\qquad
 [K_i:K_{i-1}]\le b,\qquad \gamma_L(A)=7 .
\]
Put $m_K(b)=\infty$ if there is no such tower.

\begin{thm}\label{th:tower}
On a fixed density-one set in Theorem~\ref{sc:main},
simultaneously for every Galois $K/\Q$ with
$\rho_A(G_K)\supseteq\Sp_8(\widehat\Z)$,
\[
 \boxed{\displaystyle
 m_K(b)=\begin{cases}
      \infty & b<120,\\
      42840  & 120\le b<255,\\
      765    & b\ge255 .
      \end{cases}}
\]
The same formula holds if the surjection to $A$ is required
over $L$. It even holds if one may insert further steps of
arbitrary degree whose normal closures over the current field
do not have $\Sp_8(\F_2)$ as a composition factor. The degrees
of such steps are included in $[L:K]$.
\end{thm}

\begin{proof}
Let $G=\Sp_8(\F_2)$. For a realization over $L$, the image
over $L$ preserves a nonzero totally isotropic subspace of
$A[2]$ by the odd determinant defect at two. This necessity
has no degree restriction. In a tower consider the first
step at which the image in $G$ drops. The index of the
new image divides the step degree. Its core in $G$ is
trivial by simplicity, so the normal closure of that
step has $G$ as a quotient. By the maximal subgroup
list \cite{twAtlas}, the maximal subgroups of $G$
of index less than $255$ are up to conjugacy the two
orthogonal groups of indices $120$ and $136$. They
stabilize respectively a minus and a plus quadratic
refinement of the form. This proves impossibility below
$120$, even with the additional steps allowed above.

Suppose now $120\le b<255$, with $[L:K]\le42840$.
Choose one such fixed refinement $Q$ at the first drop.
Thus $[L:K]$ is divisible by $120$ or $136$. A point field
of degree $34425$ is impossible since its admissible
multiples in this range are odd. So the final field fixes
a letter over some nonzero vector $t\in A[2]$.

We claim that the kernel on $A[2]$ in $G_K$ is transitive
on the three letters above $t$. Otherwise, being normal
in the stabilizer and acting on a transitive set of prime
size, it fixes them pointwise. The transitive action would
factor through the vector stabilizer in $G$. This stabilizer
has a normal $2$-subgroup with quotient $\Sp_6(\F_2)$,
by its action on $t^\perp/\langle t\rangle$. The quotient
is perfect and a transitive subgroup of $\mathfrak S_3$
has no nontrivial normal $2$-subgroup. This is impossible.

For the two signs the orbit sizes of a nonzero vector
under the orthogonal group are
\[
\begin{array}{c|rr}
 & Q(t)=0 & Q(t)=1\\ \hline
 - &119&136\\
 + &135&120 .
\end{array}
\]
This follows by counting zeros and using Witt extension.
The pair $(Q,t)$ therefore has $G$-orbit size at least
$120\cdot119$. Its stabilizer still contains the kernel
on $A[2]$. The orbit of the pair together with the letter
has three times that size, so $[L:K]\ge42840$.
The kernel argument is needed here. For instance
$136\cdot135$ is already divisible by $765$.

Conversely choose a minus refinement, then a nonzero
singular vector $t$, then one of the three letters over
$t$. The steps have degrees $120,119,3$. Choosing $t$
directly and then a letter gives degrees $255,3$ for
the last case of the formula. Lemma~\ref{lem:pf-descent}
supplies the models and maps in both cases.
\end{proof}

\subsection{Base fields containing all lower-dimensional torsion}

The range of base fields in Theorem~\ref{th:tower} is
substantial. We give a version in all dimensions. For
$g\ge4$ put
\[
       M_g=2^{g-1}(2^g-1), \qquad
       S_{g,\ell}=\operatorname{PSp}_{2g}(\F_\ell).
\]
Call a tower over $F$ admissible in this subsection if
at every finite step the normal closure over the previous
field has no $S_{g,\ell}$ among its composition factors,
for any prime $\ell$. Write $F_{<g}$ for the compositum
of the terminal fields of all such finite towers. It
contains, in particular, all fields constructed using
any mixture of the following operations.\par
\begin{enumerate}
\item finite steps of degree strictly less than $M_g$,
\item steps with solvable, alternating or symmetric
normal closure of any degree,
\item adjoining any torsion points on any abelian variety
of dimension less than $g$ defined over the current field.
\end{enumerate}
The assertion for torsion includes simultaneous finite
lists and arbitrary variation of the varieties along the
tower. All fields are taken inside a fixed algebraic closure.

\begin{lem}\label{tw:sections}
The three indicated types of steps are admissible.
Every finite Galois subextension of $F_{<g}/F$ has
the same exclusion of composition factors. In particular,
if a principally polarized $g$-fold has full symplectic
group in its adelic image over $F$, this still holds over
$F_{<g}$.
\end{lem}
\begin{proof}
By the minimal index formulas \cite[Table~4]{twGMPS},
the least index of a proper subgroup of $S_{g,\ell}$
is $M_g$ at two and $(\ell^{2g}-1)/(\ell-1)$ at odd
primes. These simple groups are nonalternating. For
clarity, if one were $\mathfrak A_d$, then $d$ would
be this minimal index, whereas
$d!/2>\ell^{2g^2+g}>|S_{g,\ell}|$ for $g\ge4$.
For the first inequality use the last $\lfloor d/2\rfloor$
factors and $d\ge 2^{2g-2}$ at two, $d>\ell^{2g-1}$
otherwise.

A nonabelian simple section of a subgroup of
$\mathfrak S_b$ has a faithful action of degree at most
$b$. Indeed choose the smallest degree for a subgroup
surjecting onto the simple group. An intransitive subgroup
would give a smaller such section by projecting to its
orbits and using the kernels successively. A transitive
one with transitive kernel gives a smaller example on a
point stabilizer. Otherwise the kernel orbits give a
faithful action of the quotient, since the kernel is
normal and the action on more than one orbit is
nontrivial. This proves the first two assertions about
steps.

For torsion it suffices to rule out $S_{g,\ell}$ as a
section of $\operatorname{GL}_{2g-2}(\F_p)$ for every $p$.
Indeed higher congruence kernels are $p$-groups, and a
simple section of a finite direct product is a section
of a factor, by using the kernels of projections.
At $p=\ell$ a primitive prime divisor of $\ell^{2g}-1$
exists by Zsigmondy's theorem \cite{twZsig}. It divides
the order of $S_{g,\ell}$ and not that of the smaller
linear group.

For $p\ne\ell$, the symmetric unipotent block in
$S_{g,\ell}$ is elementary abelian of rank $g(g+1)/2$.
If a section existed, this group would be a quotient
of an $\ell$-subgroup of the smaller linear group,
by taking a Sylow subgroup in its inverse image.
Over the algebraic closure such a group is monomial.
Indeed its representation is semisimple, and on each
irreducible summand one passes to the faithful quotient.
If nonabelian, take an abelian normal nonscalar subgroup,
obtained by lifting a central element of order $\ell$
modulo the centre and adjoining the centre. The weight
spaces are permuted transitively and one applies
induction to their stabilizer, which acts irreducibly
on a chosen weight space. The abelian case is immediate.

Set $n=2g-2$. The diagonal subgroup needs at most $n$
generators, the permutation image at most $v_\ell(n!)$.
For $g\ge6$ one has
\[
       n+v_\ell(n!)\le 2n-1 < g(g+1)/2 .
\]
For $g=6$ the last inequality reads $19<21$. At $g=4,5$ equality
in the bound $n+v_\ell(n!)\le g(g+1)/2$ requires
$\ell=2$ and the whole Sylow order in $\mathfrak S_6$
or $\mathfrak S_8$ in the permutation image. That Sylow
subgroup is nonabelian, hence needs strictly fewer
generators than the base-two logarithm of its order
by the Frattini quotient. This excludes the section.

For the assertion on the compositum, the normal closure
of a tower has the exclusion by induction. After taking
the normal closure of the preceding part, the remaining
normal extensions have groups normal in those for the
conjugates of the last step. Their compositum gives a
subdirect product. Composition factors of a subdirect
product of finitely many finite groups occur in the
factors, by successive projection with normal kernels.
The same argument handles finite composita of the towers,
and finite Galois subextensions give quotients.

Finally, any nontrivial finite quotient of
$\Sp_{2g}(\widehat\Z)$ has a simple quotient $S_{g,\ell}$
for some $\ell$. Use perfection, the prime-power
congruence kernels and simplicity modulo the centre.
If the symplectic group were lost after restriction,
its nontrivial image in the quotient by the restricted
image would be normal and thus provide such a composition
factor in a finite quotient of $\Gal(F_{<g}/F)$.
Here one takes a finite level witnessing failure, using
compactness. This proves the lemma.
\end{proof}

\begin{cor}\label{tw:genus}
Let $A/\Q$ be a principally polarized $g$-fold, $g\ge4$,
with full symplectic group in its adelic image and
not geometrically isomorphic as a principally polarized
variety to a smooth Jacobian. Suppose $A$ is the Prym
over $\Q$ of a double cover of a genus-$g$ curve branched
at two points. Then $\gamma_{\Q_{<g}}(A)=2g$.
In dimension four the entire table of
Theorem~\ref{th:tower} holds over $\Q_{<4}$ for the
examples there.
\end{cor}
\begin{proof}
The double cover has genus $2g$. For a smaller
Jacobian the multiplicity of $A$, if positive, is one.
The generator of the geometric Hom group is determined
up to sign. Its transported lattices are invariant over
the definition field of the curve. Any strict enlargement
gives, by scaling minimally and reducing, a nonzero
proper invariant subspace modulo some prime. This is
impossible by Lemma~\ref{tw:sections}. Hence the map is
an embedding and the induced polarization is scalar.
The scalar must be one by the kernel bound in
Theorem~\ref{sc:orbit}. A smooth Jacobian has irreducible
theta divisor, so the embedding must be an isomorphism,
contrary to hypothesis.
\end{proof}

\begin{prop}\label{tw:real}
One may start instead with the field $\Q^{\rm tr}$ of
all totally real numbers in Corollary~\ref{tw:genus}
if complex conjugation acts nontrivially on $A[2]$.
In dimension four the same is true of
Theorem~\ref{th:tower}, on a positive-density set of
parameters. In particular the extension used as base
may contain all CM fields.
\end{prop}
\begin{proof}
The subgroup over $\Q^{\rm tr}$ is normal and contains
complex conjugation $c$. At every odd prime its image
modulo $\ell$ is nonscalar since $c^2=1$ and its multiplier
is $-1$. At two use the stated assumption. Some commutator
with $\Sp_{2g}(\F_\ell)$ is noncentral, since otherwise the
commutators would give a homomorphism to the centre and
perfection would make $c$ centralize the symplectic group,
hence scalar. Lift the symplectic element with support at
$\ell$ alone. This puts a noncentral element modulo $\ell$
in the normal intersection with the individual local
symplectic group. That intersection is the entire local
group by simplicity modulo the centre and perfection,
first modulo $\ell$ and then at each higher level since
the remaining kernels are $\ell$-groups. Taking closures
gives the full product. The subsequent tower construction
is Galois over $\Q$ by conjugation invariance, so the
previous results apply. A CM field lies in
$\Q^{\rm tr}(i)$ since it is obtained over a totally
real field by adjoining a square root of a totally
negative element.

Here is a nonempty real open condition on the parameters
of Proposition~\ref{pr:tr-full}. With target coordinates
$u,v$, start near
\[
 R=x_1^2+(u^2+v^2)(x_2^2+x_3^2),\qquad
 S=x_1^2+uv(x_2^2-x_3^2).
\]
We use this pair only to specify a neighbourhood. On the
real target $R$ is positive definite and the generalized
eigenvalues are $1,\pm uv/(u^2+v^2)$. Away from the ends
they are distinct. The discriminant of the conic pencil
has a double zero at each end and no other real zeros.
On the parameter space the two double zeros are forced:
at each end the pencil has a double eigenvalue by the
prescribed double line, and near the displayed pair the
symmetric definite pencil has discriminant nonnegative
on the real line. Dividing by the two squared local
parameters leaves a nonzero continuous function there.
By compactness the absence of other real collisions
persists on a neighbourhood. Intersect with the Zariski
open used above. Thus the triple map on the genus-four
base curve $C$ is unramified over the real circle, also
at the two ends by the partition description. Its
nonempty real locus has at most three components.

The two-torsion of the Prym is the pullback of $J(C)[2]$,
by the complementary-kernel description and the two
branch points. A real genus-four curve with real points
and $s$ real components has $2^{4+s-1}$ real Jacobian
two-torsion points \cite[Propositions~1.1 and~3.2]{twGH}.
In particular complex conjugation acts nontrivially.
A small real box in this open has positive height density
by primitive lattice-point counting, and intersecting
with the density-one conditions preserves this conclusion.
\end{proof}

\section{Full monodromy on marked cubic fibres}
\label{sc:fullmon}
So far only transitivity has been needed. The proofs of
Theorems~\ref{sc:main}, \ref{sc:range}, \ref{th:allpoints},
\ref{sc:asymp} and~\ref{th:tower} are complete. To compute
splitting fields we now isolate the transposition inertia of
one chosen mark from every other mark on an arbitrary finite list.

\subsection{Sources of divisorial ramification}
\label{sc:boundary}

We next determine which loci can give inertia in the
interior. Write $R_{\rm eff}$ and $R_{\rm hyp}$ for
the effective-root and hyperelliptic-base divisors
in $\mathcal R_{3,4}$.

\begin{lem}\label{sc:interior-only}
Every ramified divisorial valuation of the cubic over a
divisor in $S^+$ has centre at the generic point of
$R_{\rm eff}$ or $R_{\rm hyp}$.
\end{lem}

\begin{proof}
Use the partial compactification by branched allowable
covers of \cite[\S5, before Theorem~5.1]{scCMZ}, on which
the Prym map is proper over $S^+$. Here allowable means
that the Prym of the admissible cover is compact.
The normalized admissible-cover stack is smooth and
quasi-finite over the moduli of stable marked base curves
by \cite[\S\S2--4]{scACV}. We may pass to the finite
quotient forgetting the ordering. Properness supplies a
centre and its closure dominates the target divisor,
so the centre has codimension one. Boundary centres
therefore have just one node on the base.

For a separating node with ramified preimage, the
normalized Pryms of both components have positive
dimension. Indeed the numbers of smooth branch marks
are one and three, and the side with one mark has positive
genus by stability. At an unramified separating node,
compactness requires a split cover on one side, by the
cycle rank of the dual graphs. This side has no marks
and positive genus, and contributes its Jacobian. The
other side contributes a positive-dimensional Prym.
Such products up to isogeny cannot dominate a divisor,
as the countably many product loci up to isogeny have
dimension at most seven. An unramified nonseparating node
gives positive torus rank, since the normalized double
cover is connected and the node has two preimages.

There remains a nonseparating node with ramified preimage.
Normalization gives a genus-two curve $C$ with a double
cover $D$ branched at six points, of which two, $a,b$,
are distinguished. The parameter space is irreducible
by the ordered-root argument in Lemma~\ref{lem:pf-pairings}.
Thus we may take general such data. The anti-invariant
rational first cohomology is that of the normalization,
since the seam at the node is invariant. Along the boundary
the Prym periods therefore agree with those of the smooth
normalized cover in rational symplectic coordinates.

Let $E$ be the degree-three root and $K=\omega_C$.
The boundary codifferential is the same multiplication
map as above for $(C,E)$, now of rank nine. In fact
$E$ is a general base point free pencil and
$H^0(K)\otimes H^0(E)\simeq H^0(KE)$ by the pencil trick.
The embedding by $KE$ has degree five and lies on the
smooth Segre quadric, the only quadric through it by
B\'ezout. This gives the one-dimensional kernel. In
both rulings $a,b$ have distinct images, since a general
pair occurs in a reduced member of $|2E|$ by base point
freeness of $2E(-a-b)$. Consequently the polar form
of the quadric is nonzero on the two images.

For the transverse direction use plumbing $uv=t$ on
the covering curve in odd coordinates about the two
ramification points over $a,b$. The quotient has smoothing
parameter $t^2$. The first derivative of the period
matrix on the anti-invariant summand is the symmetrized
product of evaluations at these points, up to a nonzero
factor \cite[\S5.1.2]{scHN}. To see it directly, take an
anti-invariant holomorphic differential on $D$ and extend
it to a relative dualizing differential. Such sections
extend by base change and projection to the odd part,
since the possible residue at the node is invariant.
Write it near the node as $f(u,v)\,du/u$ with $f$ odd.
If the original two values are $\alpha,\beta$ in the
chosen coordinates, the linear terms of $f$ are
$\alpha u-\beta v$. On the complement, fixed in the
plumbing, the first derivative has principal parts
$-\beta\,du/u^2$ and $-\alpha\,dv/v^2$, with no residues.
Pairing by the bilinear relations with a second odd
differential gives the asserted cross term. Indeed
the anti-invariant cycles can be represented by
anti-projecting cycles away from the seam, and the
seam itself has zero periods on odd forms. Evaluation at
either ramification
point agrees with evaluation in $KE$ on the base up to
a nonzero factor by the local model $z=u^2$. Thus the
transverse derivative pairs nontrivially with the
boundary kernel. The period map has full rank on a
deformation chart. If its boundary image is divisorial,
the general point has only the signs as polarized
automorphisms, so there can be no coarse ramification
either.

In the smooth-cover locus the codifferential calculation
of \cite[Theorem~2.2]{pfBCV} leaves exactly the two stated
possibilities. A base automorphism preserving the branch
divisor is irrelevant in codimension one, since it leaves
at most two moving points for the invariant divisor and
occurs on a locus of base curves of dimension at most five.
For clarity both loci have a single divisorial component.
Over the open $E^2\ne K$ the branch system is a projective
line, with roots ranging over the effective theta divisor
or the Picard variety of the hyperelliptic curve,
respectively. These parameter spaces are irreducible.
Roots of $K$ are finite on a fixed curve and give
dimension at most eight, including the branch choice.
\end{proof}

\subsection{Integral monodromy along the critical divisors}
\label{sc:pencil-monodromy}

\begin{lem}\label{sc:two-lattices}
On either divisor of Lemma~\ref{sc:interior-only}, let
$L$ be the integral homology of the Prym and $L^*$
its dual lattice for the induced polarization. Up to
rational homothety the only lattices in $L\otimes\Q$
preserved by monodromy on a dense open of the divisor
are $L$ and $L^*$. Monodromy up to a common sign suffices.
\end{lem}

\begin{proof}
Use a general base curve $C$ and a general root $E$ in
the indicated locus. In both cases $|E^2|$ is a base
point free pencil of degree four whose finite critical
values are simple, taking the divisor $2x+2y$ at infinity
when $E=\mathcal O_C(x+y)$ is effective. We justify
the assertion, including the exclusion of a second
double fibre.

For $R_{\rm hyp}$ the class $E^2$ is general in
$\operatorname{Pic}^4(C)$, so the assertion follows by
dimension. Indeed the base point, triple point and
two-double-point conditions put the class in
$K+x-y$, $3x+y$ or $2x+2y$, respectively, with $x,y$
variable. For $R_{\rm eff}$ identify every Picard
torsor with $J(C)$ by translation, and write
$\Theta=W_2(C)$. Doubling is generically injective on
$\Theta$, since no nonzero two-torsion translation
preserves the principal theta divisor. This excludes
another double fibre as $h^0(E)=1$. Moreover $[2]\Theta$
has cohomology class $16[\Theta]$ by pushforward on the
threefold. The cycles parametrized by $K+x-y$ and $3x+y$
have pushforward classes $2[\Theta]$ and $18[\Theta]$.
Indeed $x+y$ has degree two onto $\Theta$, and
multiplication by $n$ on one curve factor in the Jacobian
multiplies its homology class by $n^2$. Neither surface
can equal $[2]\Theta$ since $16$ divides neither coefficient.
This proves the assertion.

Fix a regular fibre of the pencil as branch divisor and let
$D\to C$ be the resulting double cover with root $E$.
Vary this fibre over the affine line using the sections
$b_0-tb_\infty$ of $E^2$. At a simple critical value
two branch points meet and the double cover acquires
one ordinary node with first-order smoothing. Thus
Picard--Lefschetz gives an integral transvection along
the inverse image of the joining arc, up to inversion.
Any further excluded values on the pencil can be avoided
by the paths defining the transvections.

Write $\delta_j$ for these vanishing cycles. They generate
$L=H_1(D,\Z)^-$ integrally. Here the equality follows
from the primitive inclusion of the homology of a
subtorus. To check generation, draw a star of disjoint
paths except at their common start from the regular
value to all finite critical values. Its inverse image in
$C$ is a connected graph on the four points of the fibre
with one joining arc per critical value and some pendant
arcs. Its faces are discs, since the complementary disc
downstairs has at most one branch value, at infinity.
In $D$ the vertices of the fibre are fixed, the joining
arcs come in pairs and the faces still are discs, exchanged
in pairs. On passing from the lifted graph to $D$ the
kernel on first homology is generated by oriented face
boundaries with the single relation that their sum is zero.

Let $\iota$ be the covering involution. A graph lift of an
odd class need not itself be odd. But its image under
$1+\iota$ is an invariant sum of face boundaries, hence
the norm of a sum of boundaries. Indeed invariance modulo
the single relation forces equal coefficients in each pair,
as applying the involution twice shows. Subtracting such
a sum gives an odd graph cycle. An odd graph cycle is an
integral combination of the differences of the two lifts
of joining arcs, precisely the $\delta_j$. Pendant edges
make no contribution. Furthermore two arcs sharing exactly
one endpoint give intersection $\pm1$, by the double
ramification coordinate there. The graph on arcs with
this adjacency is connected, since the underlying graph
on four vertices is connected and parallel edges have
a common nonparallel neighbour.

Let $M$ be any invariant rational lattice. Write
$\langle\ ,\ \rangle$ for the Prym pairing. The
transvections imply that
$I_j\delta_j\subset M$ for the fractional ideals
$I_j=\langle M,\delta_j\rangle$. Adjacency forces equality
of the two corresponding ideals. Thus for one fractional
ideal $I$ the integral generation gives
\[
                   I L\subset M\subset I L^* .
\]

Finally $L^*/L$ is the polarization kernel, identified with
$J(C)[2]$ by pullback. This is an irreducible monodromy
module on both divisors. Here are details to account
for the root and branch choices. For $R_{\rm eff}$ the
projection to the moduli of genus-three curves, and for
$R_{\rm hyp}$ the projection to the hyperelliptic locus,
have geometrically integral generic fibres before taking
the quotient by automorphisms, by the same Picard and
pencil descriptions. Thus the image on $J(C)[2]$ from
the base persists. One can work on the moduli stacks,
where a connected finite monodromy cover of the base stays
connected after this dominant pullback, by regularity of
the function field extension on the generic fibre. Equivalently
one can lift paths locally in the smooth loci and connect
their endpoints in the fibres. Removing proper closed sets
does not diminish the image. On the hyperelliptic locus
the eight branch points have full permutation group, acting
on even subsets modulo complements. This module is
irreducible since a transposition difference of a nonzero
class can give a pair and the pairs span. This action also
lies in the monodromy of all genus-three curves by inclusion.
The hyperelliptic involution is trivial on two-torsion,
and the covering sign preserves every lattice. It follows
that $I^{-1}M$ equals $L$ or $L^*$, as required.
\end{proof}

\subsection{Independent monodromy on the cubic fibres}
\label{sc:indep}

Let $\Omega$ be any nonempty finite union of admissible
symplectic orbits. Each $L$ determines $a$ by the
determinant. Over a small open of $S$ consider the three
points of $p$ over each marked quotient. The geometric
monodromy acts on these $3|\Omega|$ letters and may also
be recorded on any one fixed level of symplectic frames
modulo the common sign. Call its joint image $G_\Omega$,
and let $P_\Omega=G_\Omega^{(\infty)}$. Define
\[
 \begin{split}
 W_\Omega&=\prod_{L\in\Omega}\mathfrak A_3,\\
 V_\Omega&=\left\{(\sigma_L)\in
 \prod_{L\in\Omega}\mathfrak S_3:
     \prod_{L\in O}\operatorname{sgn}(\sigma_L)=1
     \text{ for every orbit }O\right\}.
 \end{split}
\]
We view these groups as acting within the triples and
trivially on the additional level. The definitions do
not depend on the orderings of the triples.

\begin{prop}\label{sc:rot}
The image of loops lifting closed to $\mathcal H_4$
is the entire group $\prod_{L\in\Omega}\mathfrak S_3$.
In particular $P_\Omega$ contains $V_\Omega$ and acts
transitively on the $3d_O$ letters of each orbit $O$.
\end{prop}

\begin{proof}
For each $L$ the map $\mathcal H_4\to S^+$ using $a\psi$
on $L$ is the quotient by $\Gamma_L=\Sp(L)$ in the common
real symplectic group. It is unramified in codimension
one as in Proposition~\ref{sc:trans}. Let $\Delta_L$
be the preimage on $\mathcal H_4$ of the divisorial
branch support of the cubic field of $p$ in the interior.
By Lemma~\ref{sc:fold-lemma} at least one component
has transposition inertia.

We claim that $\Delta_L$ and $\Delta_M$ have no common
irreducible analytic component for distinct $L,M$.
Indeed let $Z$ be such a component. Each of the two
supports has only finitely many irreducible analytic
components by Mondello and Salvati Manni
\cite[Theorem~6.5]{scMSM}, applied to the divisors after
taking a common neat level of finite index in $\Sp(T)$.
This is possible since the lattice groups are commensurable.
At neat level each divisor is Cartier on a smooth variety,
so it is a complete intersection of codimension one.
Consequently the stabilizer of $Z$ in each group has finite
index. The group generated by the two stabilizers is
discrete. Otherwise the Lie algebra of its closure would
be nonzero and invariant under a Zariski dense group,
hence the entire simple symplectic Lie algebra. This
would make the nonempty proper closed set $Z$ invariant
under a transitive action. As the generating stabilizers
have finite covolume, they have finite index in the
generated group. The sum of the translates of $L$ by
that group is thus a rational lattice invariant under
both stabilizers.

By Lemma~\ref{sc:interior-only}, $Z$ lies over the image
of one of the critical divisors considered in
Lemma~\ref{sc:two-lattices}. The stabilizer in $\Gamma_L$
contains the corresponding period monodromy up to signs.
Indeed one starts at a general point of $Z$ over the
smooth part of that image, away from all other branch
components and noncentral stabilizers, and chooses a
preimage on the critical divisor. Loops on its good open
map to that same smooth part, and their lifts stay in
$Z$. The same argument applies with $M$. Thus the common
invariant lattice is homothetic to $L$ or $L^*$ and
likewise to $M$ or $M^*$. For the fixed form $\psi$,
the elementary divisors up to common scaling are
$(1,2,2,2)$ for the original lattices and $(1,1,1,2)$
for their duals. Consequently $L,M$ are homothetic,
taking duals again in the second case. Primitivity
relative to $T$ forces equality at every prime.

Remove the excluded analytic loci from $\mathcal H_4$
over a common good open of $S$, using all the finite
correspondences and deleting the noncentral stabilizers.
The group $N$ of loops on this open of $\mathcal H_4$
acts within the triples and trivially on level. Its
projection at each $L$ is normal in the geometric group
$\mathfrak S_3$ of $p$. To check this, first pull back
the good open of $S^+$ alone, a Galois topological covering
with group $\Gamma_L/\{\pm1\}$. Further deletion of proper
analytic sets preserves surjectivity on fundamental groups
by path perturbation. At a general point of a transposition
component for $L$ there is no branch for any other mark.
A small meridian therefore gives a transposition supported
in that single triple. Normality of the projection and
conjugation within $N$ give the whole symmetric group
there, proving the first assertion.

The quotient of $G_\Omega$ recording just the blocks and
any additional level is an image of the perfect group
$\Sp(T)$, and $P_\Omega$ surjects onto it. Each block orbit
has size at least two. Indeed an invariant lattice would
be homothetic locally to $T$ by scaling to have nonzero
reduction and applying irreducibility modulo each prime,
incompatible with the type at two. Commute a transposition
in one coordinate with an element of $P_\Omega$ carrying
that coordinate to another in its orbit. The result lies
in $P_\Omega$ and is a pair of transpositions, with trivial
level action. Conjugating by $N$ gives all such pairs,
which generate $V_\Omega$. This proves the proposition.
\end{proof}

\subsection{A regular parameter extension}
\label{sc:horizontal}

\begin{prop}\label{sc:regular-strong}
The extension $\C(U_4)/\C(S)$ is regular. In fact the
two choices on $\mathcal R_{4,2}$ of ordering the branch
points and choosing a trigonal pencil are independent
quadratic choices even over an algebraic closure of
$\C(S)$.
\end{prop}

\begin{proof}
Write $k=\C(S)$ and $K=\C(\mathcal R_{4,2})$. We already
know that $K/k$ is regular by
Lemma~\ref{lem:pf-regular}. Consider the two quadratic
characters over $K$ given by these choices. It suffices
to show that no nonempty product of them is pulled back
from $k$, including the trivial character. Indeed $K$
and $\bar k$ are linearly disjoint, so that
$\Gal(K\bar k/K)=\Gal(\bar k/k)$. Any nontrivial
intersection of the compositum of the choice fields
with $K\bar k$ would give such a quadratic character.
The remaining steps in the tower are regular.

Use the allowable boundary of $\mathcal R_{4,2}$ as in
\cite[\S5, before Theorem~5.1]{scCMZ}. Consider the
divisor $B$ with a single nonseparating node, ramified
on both branches. Its generic point is described by
a smooth double cover $f:D\to C$ in $\mathcal R_{3,4}$
with branch divisor $a+b+c+d$ and a distinguished
unordered pair $\{a,b\}$. Glue this pair on $C$ and
its ramification points on $D$. The remaining branch
marks are $\{c,d\}$. There is no gluing choice for
these nodes. Irreducibility follows from the ordered
configuration with square root in
Lemma~\ref{lem:pf-pairings}.

The map $B\to S$ is dominant and is unchanged by
interchanging the distinguished and the complementary
pairs. Here is the verification. The generalized Jacobian
of the nodal covering curve is an extension of $J(D)$
by $\Gm$ with class $[w_a-w_b]$ up to sign under the
principal polarization. Indeed the torus parameter
identifies the two fibres of a line bundle, giving the
ratio of the corresponding Poincar\'e fibres. Its
restriction to the normalized Prym $P$ has class
$\alpha_{ab}\in P^\vee[2]$ as in
Lemma~\ref{lem:pf-pairings}. The norm on the torus
is squaring, by the local branch indices. Thus the
norm kernel above $P$ maps onto it by a double isogeny with dual kernel
generated by $\alpha_{ab}$. Explicitly a homomorphism
to $\Gm$ of weight two on this extension trivializes
the square of the class, and its fibre at one is the
associated double cover. It is connected since the
class is nonzero.

This is exactly the lift given by the line
$\langle\alpha_{ab}\rangle\subset\ker\nu^D$ in the
same lemma. It suffices here to identify the underlying
abelian variety, since the geometric generic $P$ has endomorphism
algebra $\Q$ by dominance and any such lift has a
unique principal polarization. The equality
$\alpha_{ab}=\alpha_{cd}$ proves the invariance, and
the three choices of line over a general $P$ prove
dominance. The extended period map uses the same
half polarization as on the smooth locus.

Both quadratic choices are unramified at the generic
point of $B$. For ordering, the specialization simply
orders $c,d$. For the trigonal choice let $u,v$ be the
residual intersection points on the canonical plane
quartic $C$ of the line through $a,b$. The two pencils
$|K_C-u|,|K_C-v|$ have product line bundle $K_C+a+b$
and the multiplication of sections is an isomorphism
by the pencil trick. Thus the canonical quadric of the
one-nodal genus-four curve is the smooth Segre quadric.
Indeed the sections of $K_C+a+b$ are precisely the
dualizing sections by the residue theorem, and no second
quadric contains the canonical curve of degree six.
The unique quadric extends in a neighbourhood by the
line of quadratic relations among canonical sections,
which has constant dimension one there. Its two rulings therefore form an
unramified double choice, specializing to the ordering
of $u,v$.

A character from $k$ specializes to a character on
$B$ invariant under interchange of the pairs, since
$B$ dominates $S$ and the valuation on $k$ is trivial.
The ordering of $c,d$ is not invariant. The two pair
orderings are independent by the connected full
ordering cover. For any product involving the rulings,
pass to the full ordering of $a,b,c,d$ with the root
retained. There the residual ordering for $a,b$ has
nontrivial inertia when their line has an ordinary
tangency at a third point, with $c,d$ general. Indeed
the map from the pair $a,b$ to its line is locally
\'etale there, since both intersections are transverse.
The other two intersections coalesce simply at an
ordinary tangent, and adjoining the square root of
the branch divisor is \'etale. The residual ordering
for $c,d$ is unramified at the same valuation. Thus
these products are not invariant either. This proves
the proposition.
\end{proof}

\subsection{The exact group over the full torsion field}
\label{sc:torsion-cubics}

Write $E_A=\Q^{\rm sol}\,\Q(A_{\rm tors})$. Every lattice
mark is defined over this field.

\begin{thm}\label{sc:independent-extensions}
Fix in advance a finite nonempty union $\Omega$ of
admissible symplectic orbits, including their similitude
translates. On a fixed density-one subset in
Theorem~\ref{sc:range} the simultaneous permutation image
over $E_A$ on these triples is exactly $V_\Omega$.
Over $\Q^{\rm sol}$ the joint image with all torsion
consists of every symplectic adelic action together with
every lift of its block permutation that acts evenly
on the $3d_O$ letters of each $O$.
In particular for distinct $L_1,\dots,L_r\in\Omega$
and any choice of one curve above each, the compositum
over $E_A$ of their fields of moduli has degree $3^r$.
The splitting fields of the $r$ triples have compositum
of degree $6^r/2^c$ over $E_A$, where $c$ is the number
of full orbits contained among these marks.
For the minimal orbit the $255$ choices cost $3^{255}$
and their splitting fields together have degree
$6^{255}/2$. Any $254$ of these splitting fields
are linearly disjoint over $E_A$.
\end{thm}

\begin{proof}
Let $m$ be the least common multiple of the multipliers
in $\Omega$. In the same Hilbert specialization include
the projective level $6m$ of Proposition~\ref{sc:rot}.
This gives a single finite representation since the union
is stable under all similitudes. For the arithmetic
version one may use all similitude frames modulo the
common sign. The regular and quadratic tower, Hilbert
specialization and passage to $\Q^{\rm sol}$ preserve the
joint perfect subgroup $P_\Omega$ as in
Theorem~\ref{sc:range}. In particular every element of
$V_\Omega$ occurs with the identity projective level.

Write $J$ for the finite image on the letters over
$\Q^{\rm sol}$ and $J_0\triangleleft J$ for its subgroup
over $E_A$. Each symplectic orbit is preserved over
$\Q(\mu_m)$ since the multiplier is cyclotomic. The
permutation sign on its $3d_O$ letters over $\Q(\mu_m)$
is therefore trivial over $\Q^{\rm sol}$, since the normal
closure of a quadratic extension of an abelian field is
solvable. Thus $J_0\subset V_\Omega$.

Full image over $\Q^{\rm sol}$ gives a surjection
\[
 \Sp(T\otimes\widehat\Z)\longrightarrow J/J_0
\]
compatible with the action on the marks. It factors through
reduction modulo $6m$. Indeed the kernel at level $m$
fixes all blocks, hence its image has exponent dividing six.
For a prime not dividing $m$ the whole local factor has
solvable image in this quotient, since the block kernel
is contained in a product of symmetric groups of degree
three. It thus acts trivially by perfection. At $\ell\mid m$
write $K_j=\ker(\Sp_8(\Z_\ell)\to\Sp_8(\Z/\ell^j))$ for
$j\ge1$. This is pro-$\ell$, so only $\ell=2,3$ need
be considered and $K_{v_\ell(m)}$ has image of exponent
dividing $\ell$. For $j\ge1$ the subgroup $K_{j+1}$ is
topologically generated by $\ell$-th powers from $K_j$.
Indeed in every layer $K_i/K_{i+1}$ for $i>j$, the
leading matrices of transvections of parameter $\ell^i$
span the symplectic Lie algebra modulo $\ell$. Multiplication
by the form identifies these matrices with rank-one
symmetric matrices, which span also in characteristic two.
Each transvection used is an $\ell$-th power of one of
parameter $\ell^{i-1}$, proving the assertion by successive
approximation.

The image of $V_\Omega$ in $J/J_0$ is now central,
since each of its elements can be lifted with level
$6m$ action a common sign. Thus $[J,V_\Omega]\subset J_0$.
This commutator subgroup contains $W_\Omega$ by commuting
single rotations with pairs of transpositions. Modulo
$W_\Omega$, the group $V_\Omega$ is the space $I$ of
binary sign vectors of sum zero on each orbit. With
$\Pi$ the perfect permutation image of the symplectic
group on the blocks, one has
\[
          [\Pi,\F_2^\Omega]=I,\qquad [\Pi,I]=I.
\]
The first equality follows from transitivity on each orbit.
For the second, for each $h\in\F_2^\Omega$ the map
$g\mapsto gh-h$ modulo $[\Pi,I]$ is a homomorphism into
an abelian group, hence zero. It follows that
$V_\Omega\subset J_0$, proving equality. Over
$\Q^{\rm sol}$ every adelic symplectic element therefore
occurs with every allowed lift, by multiplication by
$J_0$. Finally the independent rotations give transitivity
on every product of chosen triples, while projecting the
signs retains exactly one parity condition per complete
orbit. This proves the degree formulas.
\end{proof}

\subsection{Absolute splitting groups and the first point fields}
\label{sc:absolute}

\begin{cor}\label{sc:absolute-group}
For any $\Omega$ as above, the absolute image on the
letters can be required to contain all permutations
within the triples independently, with block group
the full similitude image. One may even prescribe
a positive integer $n$ in advance, divisible by all
the multipliers, and obtain the full
$\prod_{L\in\Omega}\mathfrak S_3$ over $\Q(A[n])$.

For the minimal orbit, let $F$ be any field of a letter,
$t$ its two-torsion mark, $M$ the normal closure of $F$
and $D_F=\Q(\sqrt{\operatorname{disc} F})$. Then
\[
 \begin{split}
 \Gal(M/\Q)&\simeq
   \mathfrak S_3^{255}\rtimes\Sp_8(\F_2),\\
 M\cap\Q^{\rm sol}&=D_F,\qquad [D_F:\Q]=2,\\
 M\cap E_A&=M\cap\Q(A_{\rm tors})=\Q(A[2])D_F,\\
 F\cap E_A&=\Q(t).
 \end{split}
\]
In fact $\Q(t)$ is the only proper intermediate field
strictly between $\Q$ and $F$. One may require
$M\cap\Q(A[n])=\Q(A[2])$ for any preassigned even $n$.
\end{cor}

\begin{proof}
For an actual level we
record the central ambiguity explicitly. The regular
extension in Proposition~\ref{sc:regular-strong}
preserves the entire geometric image of
Proposition~\ref{sc:rot}, with any given projective level.
Order the three
letters within each block and let $\pi(g)$ permute the
blocks by $g\in\Sp_8(\Z/n)$, preserving these orders.
The projected geometric image contains $(\pi(g),[g])$
for every $g$, since all permutations within blocks
are available. The subgroup of $g$ for which
$(\pi(g),g)$ lies in the actual geometric image therefore
surjects modulo the common sign. Perfection gives the
whole symplectic group. In particular the pair with
trivial letter action and level $-1$ occurs, so all
permutations within blocks occur with trivial actual level.
Add this finite joint representation to the Hilbert
condition. Full adelic image then gives the assertion
about the similitude action.

For the minimal orbit the block action on nonzero
two-torsion is faithful and primitive. Indeed the ordered
pairs of distinct vectors of a given symplectic pairing
form one orbit by symplectic completion, and the graph
of each pairing is connected. Any two distinct vertices
have a common neighbour for either pairing, by solving
two independent linear equations and avoiding their span.
In the wreath action any block meeting more than one
triple is a union of triples by the independent symmetric
groups. Inside a single triple the action is primitive.
This proves the subfield assertion by the block-subgroup
correspondence, as well as the formula for the normal
closure group.

Inside this group the subgroup acting evenly on all letters
is perfect, by the last commutator calculation of
Theorem~\ref{sc:independent-extensions} and perfection of
$\Sp_8(\F_2)$. The sign character cuts out the discriminant
quadratic field, giving $M\cap\Q^{\rm sol}$. The block
field $\Q(A[2])$ is contained in $M$, and the discriminant
quadratic field lies in $\Q(A_{\rm tors})$ by the Weil
pairing and Kronecker--Weber. Together they give precisely
the fixed field of $V_\Omega$ for this orbit. The theorem
therefore gives both normal intersection formulas.
Its single-curve degree gives $[FE_A:E_A]=3$, so that
$F\cap E_A=\Q(t)$ by Galois disjointness. The final
finite-level assertion follows directly from the
absolute image at level $n$.
\end{proof}

\begin{cor}\label{sc:many-sources}
All assertions of Theorem~\ref{sc:independent-extensions}
over $E_A$ persist after replacing $E_A$ by $K E_A$ for
any Galois $K/\Q$ with
$\rho_A(G_K)\supseteq\Sp_8(\widehat\Z)$, simultaneously
for every such field. In fact the entire joint image on
torsion and on any collection of triples stable under
symplectic changes of marking is unchanged when passing
from $\Q^{\rm sol}$ to $K\Q^{\rm sol}$.

For a collection of fourfolds whose joint adelic image
over $K$ contains the product of the symplectic groups,
the images for the individual sources are independent
over $K\Q^{\rm sol}$. In particular, adjoining all their
torsion to this field gives the product of the groups
$V_{\Omega_i}$ for the finite lists of the theorem.
Members with no chosen triples can also be included
in the torsion field.
\end{cor}

\begin{proof}
Every finite image of $G_{\Q^{\rm sol}}$ is perfect.
Indeed for a continuous finite quotient one can take
an open normal subgroup of $G_\Q$ whose intersection
with $G_{\Q^{\rm sol}}$ lies in its kernel. In the
resulting finite Galois group over $\Q$ the image of
$G_{\Q^{\rm sol}}$ is the perfect residual, since the
maximal solvable subextension is exactly the intersection
with $\Q^{\rm sol}$.

Take finite lists closed under the symplectic group and
finite torsion levels divisible by all their multipliers.
For an individual source, the joint finite image over
$\Q^{\rm sol}$ has solvable kernel over the symplectic
level group, contained in a product of symmetric groups
of degree three. Its simple quotients are nonabelian,
hence factor through the level group. For several sources
the joint image over $\Q^{\rm sol}$ is the direct product
of these finite images. Indeed a proper subdirect product
would, by induction and Goursat's lemma, identify nontrivial
quotients on the two sides of the induction step. Passing
to a simple quotient, only one factor on the product
side contributes, since its commuting normal images lie
in a nonabelian simple group. The identification of
simple quotients of two level groups contradicts joint
independence on torsion.

On passing to $K\Q^{\rm sol}$ the new finite image is
normal and still maps onto the whole symplectic product.
The latter assertion follows because passage from $K$
to its prosolvable extension preserves the perfect
symplectic product in every finite image, and kills
the multiplier. Thus the quotient by the new image is
solvable, being a quotient of the kernel over the level
groups. It is trivial by perfection. Compactness gives
the assertions for arbitrary collections and all levels
by taking inverse limits, and then the kernel on torsion
gives the result over the common torsion field.
\end{proof}

\subsection{The least normal field}
\label{sec:normal}

\begin{thm}\label{sc:normal}
One may require on a density-one set that the least degree of
a finite Galois extension of $\Q$ realizing genus seven be
\[
                      |\Sp_8(\F_2)|\,6^{255}.
\]
There is a unique field of this degree realizing the minimum
among Galois extensions. It is the splitting field $M$ of the
$765$ letters of multiplier two. Over $\Q^{\rm sol}$ the
corresponding degree is half as large, again attained uniquely
by $M\Q^{\rm sol}$. Both assertions allow geometric maps in
the lower bound and give maps over the stated field.
\end{thm}
\begin{proof}
Set $B=|\Sp_8(\F_2)|6^{255}$. Apply
Theorem~\ref{sc:independent-extensions} and
Corollary~\ref{sc:absolute-group} to all symplectic orbits of
size at most $B$ and their similitude translates. This is
a fixed finite prescription, however large. The two candidate
splitting degrees follow from that corollary. Suppose a normal
extension of either ground field, of degree at most $B$, contains
a letter. It contains the entire orbit of that letter, thus
all the triples over the associated symplectic orbit by
Theorem~\ref{sc:range}, taking its extra list to include the
stated orbits. Indeed the lattice orbit has size at most $B$
even over the larger base. Unless it is the line orbit, its
size $d$ is at least $11475$ by Lemma~\ref{tw:gap}. After
adjoining $E_A$ the degree would still be at least
$3^d$ by independent rotations, whereas
$3^{11475}>|\Sp_8(\F_2)|6^{255}$ (use $|\Sp_8(\F_2)|<2^{36}$).
This is impossible. Every such normal extension consequently
contains the indicated splitting field. Descent supplies the
upper bound.
\end{proof}

\section{Cubic fibres at infinitely many levels}
\label{sc:infinite-torsion}

A suitable reduction can be used repeatedly at unbounded
levels. A centralizer at two will put the required
permutations in the kernel of \emph{all} torsion actions.

\begin{thm}\label{th:infinite-primes}
Fix an even integer $r>0$ in advance. On a set of height
density one in Theorem~\ref{sc:main}, for each $A$ there
exists a Chebotarev set $\Lambda$ of rational primes of
positive density, disjoint from the divisors of $r$,
with the following property. Consider \emph{all} admissible
$(a,L)$ with
\[
           L_\ell\subseteq r^{-1}T_\ell
                    \qquad(\ell\notin\Lambda),
\]
where lattice subscripts mean completion. There is no
bound at any prime of $\Lambda$. Each such triple has
full symmetric group over
$E_A=\Q^{\rm sol}\Q(A_{\rm tors})$.
In particular each letter $D$ satisfies
\[
 [E_AF_D:E_A]=3,\qquad
 [F_D:\Q]=3|\widetilde O|,\qquad e(F_D)=3d_O .
\]
For any finite list of fourfolds from the density-one set
one may use the same $\Lambda$ for all of them, with
each torsion field formed separately. The group assertion
also holds over $K E_A$ for all the Galois fields $K$ of
Corollary~\ref{sc:many-sources}. Under the joint image
hypothesis there it holds independently for different
sources over the common torsion field.
\end{thm}

\begin{proof}
\emph{The finite prescription.}
Take as $\Omega$ all admissible marks with
$L\subseteq r^{-1}T$. This is a finite union as in
Corollary~\ref{sc:absolute-group}. Indeed $a$ divides
$r^2$ since the pairings of $a\psi$ on $L$ generate $\Z$.
The line marks of multiplier two occur. Impose
Theorem~\ref{th:allpoints} and that corollary with
actual level $2^{j+1}r^2$, where $j\ge\max(3,v_2(r^2))$.

There is a matrix $X$ over $\F_2$ of irreducible
characteristic polynomial satisfying $X+X^*=I$ for
the symplectic adjoint. Indeed take multiplication by
$x\in\F_{256}$ with $x+\bar x=1$ for $\bar u=u^{16}$.
The form $(u,v)\mapsto\operatorname{Tr}_{\F_{256}/\F_2}
(u\bar v)$ is nondegenerate alternating, and $x$ belongs
to no proper subfield. We may prescribe a similitude at
two with reduction
\[
                     I+2^j X\bmod 2^{j+1}.
\]
For instance first use the block diagonal similitude
with blocks $I,(1+2^j)I$ in a symplectic basis. The
remaining leading term is symplectic Lie algebra valued
and lifts by the transvection argument of
Theorem~\ref{sc:independent-extensions}.

For each symplectic orbit $O_0$ in $\Omega$ choose two
distinct marks $P,Q$ therein. By the absolute finite
image we can prescribe an element trivial on $A[r^2]$,
with the stated action at two, acting as a transposition
in the triple at $P$, a three-cycle in that at $Q$, and
as the identity in every other triple of $\Omega$.
Apply Chebotarev to these finite data separately for each
$O_0$. Choose distinct good primes $p_0\nmid 6r$, one for
each prescription, and a place above each so that an
arithmetic Frobenius lift $\sigma$ has exactly the
prescribed actions. The choice of a place accounts for
conjugation. We make the following finite exclusions.

Use the finite \'etale degree-three chart of the coarse
Prym map $p$ over a nonempty open in $S^+$ used above.
Spread this chart out over a localization of $\Z$, and
pull it back to the stack of polarized abelian fourfolds
of the indicated type. This only requires spreading out
the morphism from the stack to the coarse space in
characteristic zero, which can equally be done on an
atlas with its descent datum. Exclude the finitely many
primes of localization and those at which any of the
finitely many polarized quotients indexed by $\Omega$
specializes outside the chart. Thus any prime-to-$p_0$
quotient at the selected place with polarized reduction
isomorphic over $\F_{p_0}$ to one of these quotients,
and with subgroup stable under $\sigma$, has the same
Frobenius cycle type in its triple. Indeed the marked
subgroup is unramified by good reduction, so if fixed by
$\sigma$ it extends over $\Z_{p_0}$ as a finite \'etale
subgroup. Its quotient extends as an abelian scheme,
with the induced polarization by the N\'eron property
and prime-to-$p_0$ polarized descent. The special point
lies in the open, so the entire trait does. Finite
\'etale specialization compares the two fibres and
their Frobenius actions. This argument imposes no
additional excluded primes as the degree varies.

\emph{The common ray class.}
For a chosen reduction $A_0/\F_{p_0}$, write $\pi$ for
the $p_0$-power Frobenius endomorphism. Its action on
$A_0[2^j]$ is trivial, whence
\[
             \delta=(\pi-1)/2^j\in\End_{\F_{p_0}}(A_0)
\]
by the quotient property of multiplication by $2^j$.
The integral characteristic polynomial of $\delta$
\cite[(16.8)]{scOort} reduces modulo two to the
irreducible polynomial of $X$. In particular $A_0$
is simple over $\F_{p_0}$, since any proper nonzero
abelian subvariety defined there would give a proper
factor of the characteristic polynomial of $\pi$.
Thus $F=\Q(\delta)=\Q(\pi)$ has degree eight, the index
$c=[\mathcal O_F:\Z[\delta]]$ is odd, and the splitting
field is unramified at two with residue degree eight.
Here we use separability modulo two and the eight-cycle
on the roots. By the Weil absolute values the conjugates
of $\pi$ occur in pairs $z,p_0/z$, with no real root
since a real root would have degree at most two.
Complex conjugation acts centrally on the splitting
field, as is seen on the roots. In particular $F$ is CM
and Rosati on $F$ is conjugation, since
$\pi^\dagger\pi=p_0$ \cite[(3.4)]{scOort}.

Let $D$ be the compositum of these splitting fields,
using all the prescriptions and all the sources if a
finite list has been given. It is Galois, totally imaginary
and unramified at two, still of residue degree eight
there by uniqueness of local unramified extensions.
Take $C$ to be $r$ times the product of all the
indices $c$. At one fixed place of $D$ over two
choose a Teichm\"uller unit of order $17$. By the
Chinese remainder theorem choose $y\in\mathcal O_D$
congruent to this unit modulo the local part of $C$,
and to one at every other prime power of the modulus
$C\mathcal O_D$. Let $\Lambda$ consist of the rational
primes whose Frobenius in the ray class field of this
modulus is conjugate over $\Q$ to the Artin symbol of
$(y)$ over $D$, with the arithmetic Frobenius convention. This ray class field is Galois over
$\Q$ by invariance of the modulus. Discard the finitely
many primes dividing $6C$, the $p_0$ or the discriminants
of the orders $\Z[\delta]$.

This set has positive density. Every $\ell\in\Lambda$
splits completely in $D$ and has some prime above it
generated by
$\beta\equiv y\bmod C\mathcal O_D$. Indeed choose the
prime with the specified Artin symbol. Its norm is
$\ell$, so its Frobenius over $D$ agrees with the one
used over $\Q$. Ray class reciprocity then gives the
generator \cite[Chap.~V, Thms.~3.5, 3.6 and 3.23]{scMilne}. Also $\operatorname{N}_{D/\Q}(\beta)=\ell$
since $D$ is totally imaginary.

\emph{Polarized self-isogenies.}
For any one prescription write
$G=\Gal(D/\Q)$, $H=\Gal(D/F)$. The eight elements
\[
           \beta_{Hg}=\prod_{h\in H}hg(\beta)
               \qquad(Hg\in H\backslash G)
\]
generate the eight distinct primes of $F$ over $\ell$,
as is seen by extension of ideals to $D$. Their product
is $\ell$. Each lies in
$1+c\mathcal O_F\subseteq\Z[\delta]$, and is also
one modulo the odd part of $r$ in $\Z[\delta]$.
Indeed our modulus includes the extra factor $c$.

At two, identify $F\otimes\Q_2$ with the completion of
$D$ at the chosen place. Let $z$ be the specified unit
of order $17$ in this identification. The residues
of the eight elements modulo $2^{v_2(r)}$ are precisely
\[
                     z^{2^i},\qquad 0\le i<8 .
\]
Indeed the decomposition group at the chosen place has
order eight and meets $H$ trivially since two is inert
in $F$. Each coset therefore contains exactly one
decomposition element, and all the other factors are
one modulo $2^{v_2(r)}$ at this place. Frobenius acts by
squaring on the Teichm\"uller units. Conjugation acts by
the fourth power of Frobenius, so $\bar z=z^{-1}$.
Label the generators $u_i,\bar u_i$, $0\le i<4$, with
$u_i$ corresponding to $z^{2^i}$. For $0\le b_i\le e$
we obtain an actual endomorphism over $\F_{p_0}$,
\[
 \alpha_\ell=\prod_{i=0}^3 u_i^{b_i}\bar u_i^{e-b_i},
             \qquad \alpha_\ell^\dagger\alpha_\ell=\ell^e .
\]

Identify $T_\ell$ with the Tate module of $A_0$ by
specialization. The action of $\Z_\ell[\delta]=\Z_\ell^8$
splits this module into eight rank-one summands. Each
appears once since the characteristic polynomial is
separable of degree eight. By Rosati adjointness the form pairs each summand
perfectly with its conjugate and with no others. Thus
$\alpha_\ell^{-1}T_\ell$ has paired denominator exponents
$b_i,e-b_i$ in a symplectic basis.

These representatives suffice for \emph{all} the local
orbits at $\ell$. In fact $L_\ell$ is self-dual for
$\ell^e\psi$ where $e=v_\ell(a)$. Take $s$ minimal with
$L_\ell\subseteq\ell^{-s}T_\ell$, take primitive
$u\in T_\ell$ with $\ell^{-s}u\in L_\ell$, and choose
$v\in T_\ell$ with $\psi(u,v)=1$. We have $s\le e$.
The vector $\ell^{-(e-s)}v$ pairs integrally with
$L_\ell$ for $\ell^e\psi$, so lies in $L_\ell$ by
self-duality. This pair splits off unimodular planes in
the two lattices, using $u,v$ for the original lattice.
Induction gives the asserted diagonal form.

At two the action of $\Z_2[\delta]=\mathcal O_F\otimes\Z_2$
makes the Tate module free of rank one over this
unramified ring. Thus $z$ acts on $T_2$ symplectically,
commutes with $\sigma$, and each nontrivial power of it
acts irreducibly modulo two since two has order eight
modulo $17$. No such power fixes the two-component of
an admissible mark. Indeed for that component, writing
$s$ for its least denominator exponent, $s>0$ by the
polarization type, and
$(2^sL_2+2T_2)/2T_2$ is nonzero and proper by primitivity.
Via specialization regard $z$ also as the adelic
symplectic element supported at two.

\emph{Comparing the triples.}
Choose any finite set of places in $\Lambda$ and use the
above diagonal representatives at them. Write
\[
 \alpha=\prod\alpha_\ell,\quad N=\prod\ell^{e_\ell},\qquad
 d=\sum_\ell\sum_{i=0}^3(2b_{i,\ell}-e_\ell)2^i
                                      \pmod {17}.
\]
Deleting these components of an admissible mark, that
is, replacing them by standard lattices and dividing the
multiplier by $N$, leaves a mark in $\Omega$ called
its old mark $M$. Conversely $M$ and the chosen
representatives give an admissible mark. The action of
$\alpha$ on the old torsion $A_0[r]$ is exactly that of
$z^d$. Consequently the specialized polarized quotient
is isomorphic over $\F_{p_0}$ to the old quotient
indexed by $z^dM$. In fact the new subgroup is fixed by
$\sigma$, by the level condition at the old primes and
commutation with $\pi$ at the new ones. Composing
$\alpha$ with the quotient map for $z^dM$ has exactly
the required kernel at each prime, and pulls the
polarization back to $Na_0$ times the principal one for
old multiplier $a_0$. Injectivity of pullback under
isogenies proves the polarized assertion. The finite
\'etale comparison gives the promised rule
\[
 \text{cycle type at the diagonal mark with old part }M
       =\text{cycle type at the old mark }z^dM .
 \tag{*}\label{eq:branch-compare}
\]

\emph{The commutator.}
For any given mark use its old orbit $O_0$ to choose the
prescription. By full symplectic image over $\Q^{\rm sol}$
we may move the new components to diagonal representatives
and independently arrange $z^dM=P$ or $z^dM=Q$.
Choose $h\in G_{\Q^{\rm sol}}$ with adelic action $z^b$,
where $b$ is chosen so that $z^{-b}z^dM$ is neither
$P$ nor $Q$. This is possible by freeness of the order
seventeen action. Then
\[
                         h\sigma h^{-1}\sigma^{-1}
                                       \in G_{E_A}.
\]
Indeed it fixes $\Q^{\rm sol}$ by normality, and its
torsion action is trivial since $z$ commutes with
$\sigma$ at two. Its first three factors act trivially
on the chosen triple by~\eqref{eq:branch-compare} applied
to the inverse translate. The commutator therefore has
the type of $\sigma^{-1}$ on that triple. Transporting
back by conjugation, using normality of $E_A/\Q$, gives
both a transposition and a three-cycle on the original
triple over $E_A$. This proves the group assertion.
The degree formulas follow from
Theorem~\ref{th:allpoints} and $K_L\Q^{\rm sol}\subset E_A$.
The last assertions follow from Corollary~\ref{sc:many-sources}.
\end{proof}

\begin{cor}\label{cor:infinite-growth}
Fix an even $m>0$, a nilpotency class bound $c\ge0$ and
a degree bound $B\ge1$ in advance. For each $A$ in a
density-one set one can choose $\Lambda$ of positive
density as above such that the following holds
simultaneously for every Galois $F/\Q$ whose image
contains $\Sp_8(\widehat\Z)$. Write
\[
 K=F\Q^{\rm sol}\big(A[m],A[\ell^\infty]\ (\ell\in\Lambda)\big).
\]
Let $K^{(c)}$ be the compositum of
the finite Galois extensions of $K$ with nilpotent group
of class at most $c$, so $K^{(0)}=K$ and $K^{(1)}=K^{\rm ab}$.
Then $\gamma_k(A)=8$ for every extension $k/K^{(c)}$ of
degree at most $B$ prime to three. The least degree realizing
genus seven over $K^{(c)}$ is three. These statements also
hold for maps defined over the field of the curve and for
products of Jacobians of the same total genus.
\end{cor}

\begin{proof}
Use Theorem~\ref{th:infinite-primes} with $r=m(4m)^c B!$.
The image over $K$ on the adelic module is a direct product,
trivial at $\Lambda$, the principal congruence subgroup
of level $m$ at primes dividing $m$, and the full symplectic
group elsewhere. The image over $K^{(c)}$ contains the
$(c+1)$-st lower central subgroup, with closures understood.
Indeed all finite Galois quotients of
$\Gal(K^{(c)}/K)$ are nilpotent of class at most $c$.

At a full factor the whole group survives by perfection.
At $\ell\mid m$ put $j=v_\ell(m)$, $u=1+\ell^j$, and take
a primitive vector $v\in T_\ell$. With support at this
place, use the symplectic diagonal element acting by
$u,u^{-1}$ on $v$ and a symplectic partner and trivially
on the complement. Commuting a transvection
$z\mapsto z+t\psi(z,v)v$ with this diagonal element
multiplies its parameter by $u^2-1$ up to sign. Starting
with $t=\ell^j$ and iterating $c$ times gives a parameter
of valuation
\[
                j+c\,v_\ell(u^2-1)\le v_\ell(m(4m)^c).
\]
The inequality includes $\ell=2$, $j=1$, when
$v_2(u^2-1)=3$. Thus the image over $K^{(c)}$ contains
the transvection of parameter $m(4m)^c$ at every place
outside $\Lambda$, using continuous powers.

A genus-seven realization over $k$ would give a lattice
fixed by $G_k$. Its orbit over $K^{(c)}$ has at most $B$
elements. Raising the indicated transvections to $B!$
shows that every transvection of parameter $r$ outside
$\Lambda$ fixes the lattice. If $\ell^{-s}x\in L_\ell$
with $x$ primitive and $s>v_\ell(r)$, subtraction shows
that $\ell^{-1}v\in L_\ell$ for every $v$ with
$\psi(x,v)$ a unit. Such vectors span $T_\ell$ by reduction
modulo $\ell$, contradicting primitivity. Therefore
Theorem~\ref{th:infinite-primes} applies.

Over $FE_A$ the triple still has full symmetric group.
The extension $E_A K^{(c)}/FE_A$ is Galois with nilpotent
finite quotients. Hence $G_{E_A K^{(c)}}$ still acts transitively
on every indicated triple, since the
largest nilpotent quotient of $\mathfrak S_3$ has order
two. But $kE_A$ would contain a letter and
$[kE_A:K^{(c)}E_A]$ divides $[k:K^{(c)}]$ by normality,
a contradiction. A line mark is defined over $K$ since
$m$ is even, so its triple gives the cubic upper bound
with a map by descent. The curve of genus eight over
$\Q$ supplies the other upper bound. The product assertion
follows from geometric simplicity and the geometric
minimum of seven.
\end{proof}

\subsection{Simultaneous cubic independence}
\label{sc:squarefree}

Keep $r,\Lambda$ and $E_A$ from
Theorem~\ref{th:infinite-primes}, using the same set of
sources. For the marks in that theorem write
$N=\prod_{\ell\in\Lambda}\ell^{v_\ell(a)}$.
We now restrict the new part $N$ of the multiplier to
be squarefree, allowing $N=1$. There is still no bound
on the number of primes or on the size of $N$.

\begin{thm}\label{th:squarefree}
For any $s$ distinct such marks and any choice of one
letter $D_i$ in each triple,
\[
                [E_AF_{D_1}\cdots F_{D_s}:E_A]=3^s .
\]
The splitting fields of the triples over $E_A$ are
pairwise linearly disjoint. If the $N$'s are pairwise
distinct, these splitting fields are jointly linearly
disjoint, with Galois group $\mathfrak S_3^s$.
The full product assertion also holds with arbitrary new
exponents provided that the supports of the new parts
are pairwise distinct and no positive new exponent
$v_\ell(a)$ is divisible by $17$. All assertions hold
for every finite subcollection simultaneously. The same
conclusions hold over the larger torsion fields of
Corollary~\ref{sc:many-sources}, by that corollary.
\end{thm}

\begin{proof}
For each mark $L$ let
$\chi_L:G_{E_A}\to\F_2$ record the sign of its triple,
one for an odd permutation. We have
$\chi_L(g^{-1}xg)=\chi_{gL}(x)$ for $x\in G_{E_A}$,
$g\in G_\Q$. In the notation of the preceding proof,
put $C_b=h\sigma h^{-1}\sigma^{-1}$ with $h$ acting on
torsion by $z^b$ at two and trivially elsewhere.
For any diagonal mark of old part $M$ and exponent $d$,
formula~\eqref{eq:branch-compare} gives
\[
          \chi_L(C_b)=
           \one_{\{z^dM=P\}}+\one_{\{z^{d-b}M=P\}}
                          \quad\text{in }\F_2 .
 \tag{**}\label{eq:branch-sign}
\]
This is why it suffices to prescribe a single odd
permutation among the old triples.

\emph{Separation of two characters.}
For two distinct marks $L,L'$ choose the prescription
for the old orbit of $L$. Move the old part of $L$ to
$P$, calling the transported old part of $L'$ $M'$.
At a prime of $N$ the new component is a Lagrangian
in $T_\ell/\ell T_\ell$, by reduction of the self-duality
condition. Any two such Lagrangians admit a simultaneous
symplectic coordinate basis. Indeed complete a basis of
their intersection using dual bases in its symplectic
quotient, and then take partners for the intersection.
Thus at each new prime a common symplectic action puts
both marks in diagonal form, including a possible standard
lattice if the prime occurs for only one. These actions
lift and can be chosen independently of the old action.

For each coordinate pair at an occurring prime, the
contribution to $d$ is $2^i$ or $-2^i$. A standard
lattice contributes zero. If the new data differ at
some prime we can vary $d'-d$ by a nonzero element
modulo $17$, by interchanging the two axes of a pair
where they differ and adjusting a sign to preserve the
form. The change is $\pm 2\cdot2^i$ or $\pm 4\cdot2^i$.
Consequently we can ensure
\[
                         z^{d'-d}M'\ne P
\]
since the order seventeen action is free. If the new
data agree, this inequality already holds because
$M'\ne P$. Apply the further common old action $z^{-d}$.
Now the first indicators in~\eqref{eq:branch-sign} are
one and zero respectively. Choose $b$ so that both
second indicators vanish, avoiding at most two residues.
This separates the two signs, and conjugation transports
the separation back to the original pair.

\emph{All the rotations.}
For a finite collection let $J\subset\mathfrak S_3^s$
be the joint image. Its derived group lies in $C_3^s$ and
projects onto each $C_3$, by individual surjectivity.
On this vector space over $\F_3$ conjugation factors
through the binary sign image, acting by distinct
characters $(-1)^{\chi_L}$ on the respective coordinates.
A stable subspace surjecting onto every coordinate is
the whole space. Indeed averaging with each character
projects onto its coordinate, since the order of the
sign image is invertible in $\F_3$. Thus $J$ contains
all independent rotations. This proves the degree
formula by transitivity on the product of chosen
triples. Two nonzero distinct binary characters are
independent, giving the pairwise assertion.

\emph{Different squarefree parts.}
Suppose a nonempty sum of signs with distinct supports
is zero, allowing new exponents as in the last assertion. Select a term whose support $S$ among the new
primes is maximal for inclusion, and use the prescription
for its old orbit. For each $k\in\Z/17$ move its old
part to $z^kP$ and its new parts to diagonal positions.
At each $\ell\in S$ choose an alternative position by
reversing a coordinate pair with denominator exponents
$0,e_\ell$, which exists by primitivity and the local
normal form. This changes its contribution by some
$a_\ell=\pm2e_\ell 2^i\ne0\bmod17$. These choices
are independent of $k$, and each reversal is supported
at that prime. After reversing precisely the positions
in $U\subseteq S$ the exponent is
$d_U=d_\varnothing+\sum_{\ell\in U}a_\ell$.

Transport the relation by each of these simultaneous
actions, evaluate at $C_1$ and sum over all $U$ in
$\F_2$. Every other term cancels, since it lacks at
least one prime of $S$ and its transported mark is
unchanged by the corresponding reversal. This cancellation
does not require the other terms to be diagonal. By
\eqref{eq:branch-sign} the remaining contribution for
each $k$ is
\[
 \sum_{U\subseteq S}
       \left(\one_{\{k=-d_U\}}+\one_{\{k=1-d_U\}}\right).
\]
These seventeen coefficients cannot all vanish. Indeed
the corresponding polynomial modulo $X^{17}-1$ is
\[
       X^{-d_\varnothing}(1+X)
                        \prod_{\ell\in S}(1+X^{-a_\ell}),
\]
nonzero at a primitive seventeenth root in $\F_{256}$.
This proves independence of the signs. Applying the
rotation argument above, which only needs distinct
characters and the individual symmetric groups, gives
the full product also for the stated higher exponents.
\end{proof}

\begin{rem}
Full symmetric products over arbitrary collections
with repeated $N$ would be false. Already at $N=1$
the $255$ line triples have the joint parity condition
of Theorem~\ref{sc:independent-extensions}.
\end{rem}

\subsection{Growth of the fields of all letters}
\label{sc:field-growth}

\begin{cor}\label{cor:torsion-count}
For $A$ as in Theorem~\ref{th:infinite-primes} put
\[
       U_A(X)=E_A\big(F_D:\ [F_D:\Q]\le X\big)
\]
using the geometric genus-seven realizations of
Theorem~\ref{th:allpoints}. Then $U_A(X)/E_A$ is finite
Galois and, as $X\to\infty$,
\[
 \frac{X^{11/10}}{\log X}
           \ll_A\log [U_A(X):E_A]\ll X^{9/8}.
\]
Moreover $\Gal(U_A(X)/E_A)$ admits a quotient
$\mathfrak S_3^{s}$ with
$s\gg_A X^{1/8}/\log X$. The factors may be chosen
from different rational orbits of polarized quotients.
If one uses at most one triple per such orbit, the
number of factors is $O(X^{1/8})$.
\end{cor}

\begin{proof}
Finiteness and both upper bounds follow from
Theorem~\ref{sc:asymp}, since a triple has splitting
degree at most six over $E_A$ and each counted field
has $[K_L:\Q]\le X$. Normality follows from stability
of the list under conjugation.

Use a line mark at two. At a single prime $\ell\in\Lambda$
take a Lagrangian modulo $\ell$ and no other new part.
There are $\prod_{i=1}^4(\ell^i+1)\asymp\ell^{10}$
choices at $\ell$, and each resulting letter has degree
$765\prod_{i=1}^4(\ell^i+1)$ over $\Q$. Sum over primes
in $[Y/2,Y]$ with $Y$ a sufficiently small constant
times $X^{1/10}$. There are $\gg_A Y/\log Y$ such primes
in $\Lambda$ by Chebotarev. All the independent
rotations of Theorem~\ref{th:squarefree} contribute
to the degree, giving the lower bound.

For the symmetric product use instead the distinguished
orbit of exponent two at $\ell$ in the proof of
Theorem~\ref{sc:asymp}. Its size is
$\ell(\ell^8-1)/(\ell-1)\asymp\ell^8$.
Now take $Y$ a sufficiently small constant times
$X^{1/8}$ and choose one mark per prime. The supports
are distinct, and Theorem~\ref{th:squarefree} applies
with new exponent two. The multipliers distinguish
the rational orbits.
\end{proof}

\section*{Acknowledgment}
OpenAI's ChatGPT contributed to the development of the arguments,
the literature search, the drafting of the manuscript and the
review of the proofs.

\end{document}